\pdftrailerid{}
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,top=1.05in,bottom=1.04in,left=1.10in,right=1.10in,
 headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newpxtext,newpxmath}
\expandafter\def\csname SourceSansPro@scale\endcsname{.93}

\usepackage{microtype,fancyhdr,xcolor}
\usepackage[hypertexnames=false,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{172F43}
\definecolor{teal}{HTML}{00645E}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={Vacuum transport without a prescribed wavelength},
 pdfauthor={}, pdfcreator={}, pdfproducer={}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\avg}{\operatorname{avg}}
\newcommand{\MM}{\mathsf M}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cG}{\mathcal G}
\newcommand{\cV}{\mathcal V}
\newcommand{\hD}{\widehat D}
\newcommand{\Sq}{\mathsf S}
\newcommand{\vk}{\varkappa}
\newcommand{\trp}{\tr_{\mathrm{phys}}}
\newcommand{\bt}{\mathbf t}
\newcommand{\sv}{\mathsf v}
\newcommand{\Sym}{\mathrm{Sym}}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\small\sffamily\bfseries\color{teal}PREPRINT \quad / \quad DECEMBER 2026\par}
\vspace{15pt}
{\LARGE\bfseries\color{ink}Vacuum transport without \\[4pt] a prescribed wavelength\par}
\end{center}
\vspace{10pt}
\begin{abstract}
In spacetime dimension $m\ge4$, let smooth vacuum Lorentzian metrics $g_i$ converge locally uniformly in a fixed smooth atlas to a smooth Lorentzian metric $g$, with first derivatives locally bounded in $L^p$ for some $p>3$. No coordinate gauge, single-phase ansatz, frequency-scale ratio or second-derivative bound is assumed. Along a common subsequence, the physical transverse trace of the quadratic microlocal defect defines an even nonnegative locally finite measure on null covectors whose second moment equals the Einstein tensor $G^{ab}(g)\,\dd V_g$ and whose homogeneous degree-two functional satisfies the weak transport equation for the null geodesic Hamiltonian. This establishes the homogeneous Einstein--massless Vlasov forward limit of Burnett's conjecture in the $W^{1,p}_{\mathrm{loc}}$ ($p>3$) smooth-limit regime. The decisive step is to let a longer gravitational wave within the sequence participate in testing the divergence equation of two shorter waves, retaining the subprincipal change of propagation direction that disappears from the principal symbol alone. This version writes out every non-classical estimate of the argument: the paraproduct commutators, the shrinking-ball reduction, the spherical-cap interpolation, the comparable-frequency Ward identity, the long-wave detector with its band-varying commutator, the covariance ideal off the signed null diagonal, and three constructions isolating the roles of the mixed test, the order of limits and the cap estimate.
\end{abstract}

\section{Statement and scope}

How can a sequence of vacuum gravitational fields converge to a spacetime containing matter? Because the Einstein tensor contains products of first derivatives, high-frequency waves of vanishing metric amplitude can leave behind a nonzero limiting stress tensor \cite{burnett}. Knowing the second moment of that effective radiation at every point still leaves its directional distribution undetermined: equal counterpropagating beams along the axes of an orthonormal spatial frame and an isotropic radiation bath of the same energy density share identical stress tensors at an instant, yet evolve into different futures. Burnett conjectured that the effective matter emerging from high-frequency vacuum gravity must propagate along null geodesics as a collisionless gas of massless particles, that is, that weak limits of vacuum metrics with uniformly bounded first derivatives solve the Einstein--massless Vlasov system \cite{burnett}.

Previous proofs of the forward transport law have relied on structure that fixes either the gauge or the scales. Huneau and Luk \cite{hl19} proved the forward conjecture for $\mathbb U(1)$-symmetric vacuum metrics in an elliptic gauge, introducing a trilinear compensated compactness argument. Guerra and Teixeira da Costa \cite{gtc} treated oscillations in the wave-map systems arising in symmetry and obtained homogenization results for the Einstein equations in that setting, again with an elliptic gauge. Without symmetry, Huneau and Luk \cite{hl24} proved the forward conjecture in generalized wave coordinates, assuming pointwise bounds $|\partial g_n|\lesssim1$ and second-derivative bounds tied to the wave amplitude. The null support, nonnegativity and stress representation in their theorem hold without the second-derivative bounds, but their transport equation uses them, and their Remark~1.3(2) states that it remains an open problem to prove or disprove Burnett's conjecture in generalized wave coordinates without any assumption on the second derivatives of $g_n$. When the limit is smooth, their bound $|\partial g_n|\lesssim1$ and uniform convergence give \eqref{eq:M1} for every $p<\infty$, so Theorem~\ref{thm:main} applies in that regime without requiring generalized wave coordinates. Their stress identity uses $\Ric(g)$ and ours $G(g)$; these agree because taking $v=\psi g$ in \eqref{eq:M2} and using $q_g=0$ on the support of $\mu$ gives $R(g)=0$, so $\int G^{ab}(g)v_{ab}\,\dd V_g=\int\Ric^{ab}(g)v_{ab}\,\dd V_g$. In the reverse direction, Luk and Rodnianski \cite{lr} constructed high-frequency vacuum limits producing null dust shells, and Touati \cite{touati} proved the reverse Burnett conjecture for null dusts. Compared with Burnett's formulation, which assumes uniformly bounded first derivatives \cite{burnett}, we assume only $L^p$ bounds with $p>3$, which is still more than the $p=2$ of weak $H^1_{\mathrm{loc}}$ convergence, together with a smooth limit, and no symmetry, coordinate condition, second-derivative bound or relation between the wavelengths present in the sequence.

Removing both coordinate gauge conditions and prescribed wavelength scales raises a sharp multiscale obstacle. Two short waves can beat at the wavelength of a third, much longer wave in the same family. A fixed smooth background probe averages out their phase correlation, whereas keeping only the normalized principal wave equation loses the first-order change of propagation direction across the beat. We resolve this by using the long gravitational wave itself, weighted at its metric amplitude rather than its gradient, as a test multiplier in the divergence Euler--Lagrange equation of the short waves.

\begin{theorem}\label{thm:main}
In a smooth chart of spacetime dimension $m\ge4$, let smooth vacuum Lorentzian metrics $g_i$ converge locally uniformly to a smooth Lorentzian metric $g$, with
\begin{equation}\label{eq:M1}\tag{M1}
 \sup_i\|\partial g_i\|_{L^p(\Omega_0)}<\infty
 \qquad\text{on every compact }\Omega_0\text{, for some }p>3.
\end{equation}
No condition is imposed on the coordinate gauge or on the ratio of frequencies. After passage to a common subsequence, the physical part of the quadratic defect defines an even, nonnegative, locally finite measure $\mu$ on Euclidean unit covectors, supported on null directions of $g$, satisfying
\begin{equation}\label{eq:M2}\tag{M2}
 \int G^{ab}(g)v_{ab}\,\dd V_g=\int \xi^a\xi^b v_{ab}\,\dd\mu,\qquad
 \int \{q_g,a\}\,\dd\mu=0,\qquad q_g=g^{cd}\xi_c\xi_d .
\end{equation}
Here $\xi^a=g^{ab}\xi_b$, $v$ is any smooth compactly supported symmetric covariant two-tensor, and $a(x,\xi)$ is smooth away from $\xi=0$, homogeneous of degree one for positive dilations, and compactly supported in $x$. Homogeneous degree-two integrands in $\xi$ are evaluated on Euclidean unit covectors in the chart, with $\{q_g,a\}=\partial_\xi q_g\cdot\partial_x a-\partial_x q_g\cdot\partial_\xi a$. Across a countable smooth atlas with fixed transition maps, the resulting degree-two functional patches canonically along a common diagonal subsequence.
\end{theorem}

Equation \eqref{eq:M2} is the homogeneous Einstein--massless Vlasov system: it determines how the angular energy distribution propagates without fixing a radial frequency spectrum, and it makes no claim of uniqueness of $\mu$ from $g$ alone or of weak $H^1_{\mathrm{loc}}$ closure ($p=2$). Changing coordinate identifications along the sequence $i$ requires separate hypotheses on the diffeomorphisms.

\begin{remark}[What $\mu$ is, chart by chart]
Both integrands in \eqref{eq:M2} are homogeneous of degree two in $\xi$: $\xi^a\xi^bv_{ab}$ obviously, and $\{q_g,a\}$ because $q_g$ has degree two and $a$ degree one. We therefore regard $\mu$ as the linear functional $\beta\mapsto\int\beta\,\dd\mu$ on continuous functions $\beta(x,\xi)$, homogeneous of degree two in $\xi$ and compactly supported in $x$, realized in each chart by integrating $\beta(x,\widehat\xi)$ against a measure on the Euclidean unit cosphere bundle. Under a transition $x=\theta(x')$ with $J=\mathrm D\theta$, a covector $\xi$ at $x$ corresponds to $\xi'=J^\top\xi$ at $x'$. Since $\beta$ is homogeneous of degree two, its value at a Euclidean unit covector $\xi$ of the first chart equals $|J^\top\xi|^2$ times the value of the transformed observable at the unit covector $\widehat{J^\top\xi}$ of the second chart, so the two unit-sphere realizations differ exactly by the weight $|J^\top\xi|^2$ and a change of variables on the sphere. Section~\ref{sec:stress} shows that the two realizations agree on overlaps (along a diagonal subsequence) and that the cotangent map preserves $\{q_g,a\}$. No choice of auxiliary norm on covectors enters the functional itself.
\end{remark}

\paragraph{Roadmap.}
Section~\ref{sec:action} derives the stress identity from the second variation of the action and reduces transport to the vanishing of a single localized cubic integral; it also proves the commutator estimate used throughout. Section~\ref{sec:localization} reduces that cubic to a flat-background statement (Lemma~\ref{lem:flat}) by shrinking-ball rescaling, keeping the forcing in the per-ball energy and the oscillating coefficients in the divergence equation. Section~\ref{sec:caps} proves the normalized principal equation, the trilinear and cap estimates, and the vanishing of the comparable-frequency part of the cubic via a torus Ward identity, a projected Ricci identity and collinearity of Lorentzian null triangles. Section~\ref{sec:separated} isolates the separated-frequency part as a limiting distribution in two directions and tests the band-projected divergence equation against the long wave, producing the subprincipal relation. Section~\ref{sec:diagonal} eliminates the separated part off the signed null diagonal by linear and Lorentz covariance, kills the remaining diagonal collar by cap interpolation, and gives three examples of what the weaker constraints allow.

\paragraph{Notation.}
To avoid collisions we fix the following. $D=-\ii\partial$, $\Lambda=|D|$, $\hD=D/|D|$; a hat on a nonzero vector denotes its Euclidean unit direction. Field (array) indices are $A,B,C$; derivative indices are $\alpha,\beta$. Calligraphic $\cA,\cA_1,\cA_r$ denote skew Fourier operators; $\cG_\xi$ is the gauge space; $\cJ_1,\dots,\cJ_4$ are ideals of angular forms; $\cV$ is the cubic vertex. $\MM$ is the Hardy--Littlewood maximal operator and $\Sq$ a dyadic square function. The letter $q$ without subscript is an auxiliary Lebesgue exponent; the null quadratic forms always carry a metric subscript, $q_g$ or $q_b$. The dyadic gap is $K$, the cap radius is $\delta$, the number of caps is $N_\delta$, and the bad-ball threshold of Section~\ref{sec:localization} is $\Upsilon$. We write $\vk=\lfloor m/2\rfloor+1$ for the number of derivatives in Mikhlin's theorem and $N_0=2m+2\vk+1$.

\section{The two variations of the action}\label{sec:action}

Throughout write $h=g_i-g$, suppressing $i$, pre-cut off on slightly larger charts when needed. Smooth compact cutoffs of $h$ converge to zero in every finite $L^s$ and have bounded gradients in $L^s$ for $1\le s\le p$. Decreasing $p$ if necessary, take $3<p<\infty$. We use signature $(-+\cdots+)$ and vary the covariant metric.

\subsection{Arrays, the first-derivative density and its Hessian}\label{sec:arrays}

Let $\Sym$ be the space of real symmetric $m\times m$ arrays. We fix the Frobenius-orthonormal basis $E_A$, $1\le A\le m(m+1)/2$, consisting of the matrices $\mathbf e_a\mathbf e_a^\top$ and $(\mathbf e_a\mathbf e_b^\top+\mathbf e_b\mathbf e_a^\top)/\sqrt2$ for $a<b$, where $\mathbf e_a$ is the standard basis of $\mathbb R^m$. Components are $U_A=U\cdot E_A$, where $U\cdot W=\sum_{a,b}U_{ab}W_{ab}$. In this basis ordinary matrix transposes, traces and Euclidean orthogonal projections on $\Sym$ coincide with adjoints for the inner product, which is what makes the projection $G_\xi$ below smooth and self-adjoint.

With $j_g=\sqrt{|\det g|}$ and the standard first-derivative (Einstein) density, the Einstein--Hilbert density differs from
\begin{equation}\label{eq:M3}\tag{M3}
 j_g g^{ab}(\Gamma^c_{ad}\Gamma^d_{bc}-\Gamma^c_{ab}\Gamma^d_{cd})
 =\tfrac12 C^{\alpha\beta}_{AB}(g)\partial_\alpha g_A\partial_\beta g_B,
 \qquad C^{\alpha\beta}_{AB}=C^{\beta\alpha}_{BA},
 \qquad P_g(\xi)_{AB}=C^{\alpha\beta}_{AB}(g)\xi_\alpha\xi_\beta ,
\end{equation}
by an exact divergence $\partial_a(j_gW^a)$ with $W^a=g^{bc}\Gamma^a_{bc}-g^{ab}\Gamma^c_{bc}$. Since the left side is a quadratic form in $\partial g$ with coefficients smooth in $g$, the coefficients $C(g)$ are uniquely determined by requiring the displayed paired symmetry, which exchanges the derivative indices $\alpha,\beta$ and the field indices $A,B$ \emph{together}. The first variation of the action $S$ paired with $v$ is $-\int G^{ab}(g)v_{ab}\,\dd V_g$. Denote by $L_g$ its formally self-adjoint Hessian operator, with principal symbol $P_g$.

\begin{lemma}[The Hessian symbol]\label{lem:P}
For a constant Lorentzian metric $b$, set $q_b(\xi)=b^{-1}(\xi,\xi)$, $U_\xi=U(\xi^\sharp,\cdot)$, $U_{\xi\xi}=U(\xi^\sharp,\xi^\sharp)$, and contract indices with $b$. Then
\[
 \begin{aligned}
  j_b^{-1}P_b(\xi)(U,W)={}&\langle U_\xi,W_\xi\rangle_b-\tfrac12 q_b(\xi)\langle U,W\rangle_b\\
  &-\tfrac12 U_{\xi\xi}\tr_b W-\tfrac12 W_{\xi\xi}\tr_b U+\tfrac12 q_b(\xi)\tr_b U\tr_b W .
 \end{aligned}
\]
Equivalently $P_b(\xi)(U,W)=-j_b\langle\Ric'_b(\xi)U-\tfrac12 b\,\tr_b\Ric'_b(\xi)U,\;W\rangle_b$, where
\[
 2\Ric'_b(\xi)U=q_b(\xi)U+\xi\otimes\xi\,\tr_b U-\xi\otimes U_\xi-U_\xi\otimes\xi .
\]
\end{lemma}

\begin{proof}
Freeze $g=b$ in the coefficients and substitute $\partial_a g_{cd}\mapsto\xi_aU_{cd}$. The lowered Christoffel symbols become $\gamma_{e,ad}=\tfrac12(\xi_aU_{ed}+\xi_dU_{ea}-\xi_eU_{ad})$. Contracting, $b^{df}\gamma_{f,cd}=\tfrac12\xi_c\tr_bU$ and $b^{ad}\gamma_{e,ad}=(U_\xi)_e-\tfrac12\xi_e\tr_bU$, so $b^{ab}\Gamma^c_{ab}\Gamma^d_{cd}\mapsto\tfrac12U_{\xi\xi}\tr_bU-\tfrac14q_b(\tr_bU)^2$. For the other contraction write $\gamma=\tfrac12(X+Y-Z)$ with $X_{ead}=\xi_aU_{ed}$, $Y_{ead}=\xi_dU_{ea}$, $Z_{ead}=\xi_eU_{ad}$. The contraction $b^{ab}b^{ce}b^{df}\gamma_{e,ad}\gamma_{f,bc}$ pairs $\gamma_{e,ad}$ with $\gamma_{d,ae}$, and the index pattern $(e,a,d)\mapsto(d,a,e)$ fixes $X$ and exchanges $Y$ and $Z$; hence it equals $\tfrac14\big(X\cdot X-(Y-Z)\cdot(Y-Z)\big)$, with $X\cdot X=Y\cdot Y=Z\cdot Z=q_b\langle U,U\rangle_b$ and $Y\cdot Z=\langle U_\xi,U_\xi\rangle_b$. Hence $b^{ab}\Gamma^c_{ad}\Gamma^d_{bc}\mapsto\tfrac12\langle U_\xi,U_\xi\rangle_b-\tfrac14q_b\langle U,U\rangle_b$. Subtracting, multiplying by $j_b$ and polarizing with the factor $\tfrac12$ of \eqref{eq:M3} gives the first formula. For the second, $\tr_b\Ric'_b(\xi)U=q_b\tr_bU-U_{\xi\xi}$, and expanding $\langle\Ric'_bU-\tfrac12b\tr_b\Ric'_bU,W\rangle_b$ reproduces the first formula with the opposite sign, term by term.
\end{proof}

The map $\Ric'\mapsto\Ric'-\tfrac12b\tr_b\Ric'$ (trace reversal) has inverse $E\mapsto E-\tfrac1{m-2}b\tr_bE$, so it is invertible for $m\ge4$; together with index raising by $b^{-1}$ and the factor $-j_b$, Lemma~\ref{lem:P} expresses $P_b(\xi)U$ as a fixed invertible linear image $P_b(\xi)U=\mathfrak T_b(\Ric'_b(\xi)U)$ of the linearized Ricci symbol.

\subsection{The gauge kernel and the physical trace}\label{sec:kernel}

Write $\xi\odot V=\xi\otimes V+V\otimes\xi$ for covectors $\xi,V$, and $\cG_\xi=\{\xi\odot V\}$.

\begin{lemma}[Kernel and physical quotient]\label{lem:kernel}
Let $b$ be a constant Lorentzian metric and $\xi\ne0$.
\begin{enumerate}
\item $P_b(\xi)(\xi\odot V,W)=0$ for all $V,W$, and $V\mapsto\xi\odot V$ is injective.
\item If $q_b(\xi)\ne0$, then $\ker P_b(\xi)=\cG_\xi$.
\item If $q_b(\xi)=0$, fix a timelike vector $\bt$ and put $U^\circ=U-\xi\odot V$ with
\begin{equation}\label{eq:M4}\tag{M4}
 V=\frac{U(\bt,\cdot)}{\xi(\bt)}-\frac{\xi\,U(\bt,\bt)}{2\xi(\bt)^2} .
\end{equation}
Then $U^\circ(\bt,\cdot)=0$, and $U\in\ker P_b(\xi)$ if and only if $U^\circ$ is spatial, trace-free and transverse: $U^\circ(\bt,\cdot)=0$, $\tr_bU^\circ=0$, $U^\circ_\xi=0$. On these tensors $\langle\cdot,\cdot\rangle_b$ is positive definite, so it identifies the physical quotient $\ker P_b(\xi)/\cG_\xi$, of dimension $m(m-3)/2$.
\item For $V_1,V_2\in\ker P_b(\xi)$ at $q_b(\xi)=0$, and for the derivative $\dd$ of the symbol in either $b$ or $\xi$ at fixed arrays,
\begin{equation}\label{eq:M5}\tag{M5}
 V_2\cdot(\dd P_b(\xi))V_1
 =-\tfrac12\sqrt{|\det b|}\,(\dd q_b(\xi))\,\langle V_2^\circ,V_1^\circ\rangle_b .
\end{equation}
In particular $\langle V_2^\circ,V_1^\circ\rangle_b$ is independent of $\bt$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $U=\xi\odot V$ one has $U_\xi=q_bV+b^{-1}(\xi,V)\xi$, $\tr_bU=2b^{-1}(\xi,V)$, $U_{\xi\xi}=2q_b\,b^{-1}(\xi,V)$ and $\langle U,W\rangle_b=2W(\xi^\sharp,V^\sharp)$. Substituting into Lemma~\ref{lem:P},
\[
 \begin{aligned}
 j_b^{-1}P_b(\xi)(U,W)={}&q_bW(\xi^\sharp,V^\sharp)+b^{-1}(\xi,V)W_{\xi\xi}-q_bW(\xi^\sharp,V^\sharp)\\
 &-q_b\,b^{-1}(\xi,V)\tr_bW-b^{-1}(\xi,V)W_{\xi\xi}+q_b\,b^{-1}(\xi,V)\tr_bW,
 \end{aligned}
\]
which vanishes. If $\xi\odot V=0$, contract with a vector $y$ with $\xi(y)=1$: $V=-V(y)\xi$, and then $-2V(y)\xi\otimes\xi=0$ forces $V=0$.

(2) By invertibility of $\mathfrak T_b$, $\ker P_b(\xi)=\ker\Ric'_b(\xi)$. If $\Ric'_b(\xi)U=0$ and $q_b(\xi)\ne0$ then $U=q_b^{-1}\,\xi\odot(U_\xi-\tfrac12\xi\tr_bU)\in\cG_\xi$; the converse is (1).

(3) Since $(\xi\odot V)(\bt,\cdot)=\xi(\bt)V+V(\bt)\xi$ and $V(\bt)=U(\bt,\bt)/(2\xi(\bt))$, we get $(\xi\odot V)(\bt,\cdot)=U(\bt,\cdot)$. Note $\xi(\bt)\ne0$ because $\xi$ is null and nonzero and $\bt$ is timelike. By (1), $U\in\ker P_b(\xi)$ iff $U^\circ\in\ker\Ric'_b(\xi)$. With $q_b(\xi)=0$ and $U^\circ(\bt,\cdot)=0$, evaluating $2\Ric'_b(\xi)U^\circ$ on $(\bt,\bt)$ gives $\xi(\bt)^2\tr_bU^\circ$, so $\tr_bU^\circ=0$; evaluating it on $(\bt,\cdot)$ then gives $-\xi(\bt)U^\circ_\xi$, so $U^\circ_\xi=0$. Conversely every term of $2\Ric'_b(\xi)U^\circ$ vanishes for such $U^\circ$. In a $b$-orthonormal frame with first vector proportional to $\bt$, $U^\circ$ has only spatial components and $\langle U^\circ,U^\circ\rangle_b=\sum_{i,j\ge1}(U^\circ_{ij})^2$. If $\xi\odot V$ annihilates $\bt$ then $V$ is proportional to $\xi$ and then vanishes, so the sum $\cG_\xi+\{U^\circ\}$ is direct. The spatial symmetric arrays have dimension $m(m-1)/2$; the trace and the $m-1$ transversality conditions are independent, leaving $m(m-3)/2$.

(4) Write $V_k=\xi\odot Y_k+V_k^\circ$. Differentiating the identity $P_b(\xi)(\xi\odot Y,W)=0$ gives $(\dd P_b)(\xi\odot Y,W)=-P_b(\xi)(\dd(\xi\odot Y),W)$, which vanishes for $W\in\ker P_b(\xi)$; so the gauge parts drop out. For the transverse parts use Lemma~\ref{lem:P}: at the point in question $V^\circ_{k,\xi}=0$, $\tr_bV^\circ_k=0$ and $q_b=0$, so every term except $-\tfrac12q_b\langle V_2^\circ,V_1^\circ\rangle_b$ is a product of two vanishing factors and has vanishing derivative; the derivative of $j_b$ multiplies $P_b(\xi)(V_2^\circ,V_1^\circ)=0$. What remains is \eqref{eq:M5}. The left side does not involve $\bt$, and the $\xi$-derivative of $q_b$ at $\xi\ne0$ is $2\xi^\sharp\ne0$, so the pairing $\langle V_2^\circ,V_1^\circ\rangle_b$ is independent of $\bt$.
\end{proof}

\subsection{A smooth probe measures stress}\label{sec:stress}

By the $L^2$ microlocal defect measure theorem \cite{gerard} applied to $\Lambda h$ after smooth chart cutoff (bounded in $L^2$ and converging weakly to zero), a subsequence defines a positive Hermitian matrix Radon measure $M$ on $x$ and Euclidean unit directions $\xi\in\mathbb S^{m-1}$ with
\[
 \langle Q\Lambda h,\Lambda h\rangle\longrightarrow\int\tr\big(\sigma_0(Q)(x,\xi)\,\dd M\big)
\]
for every compactly supported classical matrix pseudodifferential operator $Q$ of order zero. Conjugating by $\Lambda^{-1}$ at high frequency, the same holds for principal order-two quadratic forms on $h$; lower-order commutators vanish by strong $L^2$ convergence and bounded $H^1$ norm, and $M$ is independent of the outer chart cutoff on the interior. Reality of $h$ gives $\dd M(x,-\xi)=\overline{\dd M(x,\xi)}$.

\begin{lemma}[Divergence form]\label{lem:M6}
In local coordinates the vacuum Euler--Lagrange equation for $g_i$ takes the form
\begin{equation}\label{eq:M6}\tag{M6}
 \partial_\alpha\big(C^{\alpha\beta}(g_i)\partial_\beta h\big)=F_i,\qquad F_i=O_{L^{p/2}_{\mathrm{loc}}}(1),
\end{equation}
with $F_i=\tfrac12\dd C_{g_i}[\cdot](\partial g_i,\partial g_i)-\partial_\alpha(C^{\alpha\beta}(g_i)\partial_\beta g)$, so $|F_i|\lesssim 1+|\partial h|^2$ locally.
\end{lemma}

\begin{proof}
The Euler--Lagrange expression of $\tfrac12C(g)\partial g\partial g$ in the component $g_E$ is $\tfrac12\partial_{g_E}C^{\alpha\beta}_{AB}\,\partial_\alpha g_A\partial_\beta g_B-\partial_\alpha(C^{\alpha\beta}_{EB}\partial_\beta g_B)$, using the paired symmetry; it equals $-j_gG^E(g)$ up to index raising, and vanishes for vacuum $g_i$. Subtract $\partial_\alpha(C(g_i)\partial_\beta g)$. Every term is bounded by $C(1+|\partial g_i|)^2$, with constants depending on bounds for $g$ in $C^2$ and for $g_i,g_i^{-1}$ in $L^\infty$.
\end{proof}

\begin{proposition}[Stress identity]\label{prop:stress}
$P_gM=MP_g=0$. Define $\dd\mu=\tfrac14j_g\trp\dd M$ on the null cone $q_g(\xi)=0$ and $\mu=0$ elsewhere, where $\trp$ is the Hermitian extension of the transverse pairing $\langle U^\circ,W^\circ\rangle_g$ of Lemma~\ref{lem:kernel}(3) applied to the density of $M$. Then $\mu$ is even, nonnegative and locally finite, and the first identity of \eqref{eq:M2} holds.
\end{proposition}

\begin{proof}
Pair \eqref{eq:M6} with $Qh$ for a compactly localized order-zero matrix operator $Q$. Since $Qh\to0$ in every finite $L^s$ and $F_i$ is bounded in $L^{p/2}$, $\int F_i\cdot Qh\to0$; this uses only $p>2$. Integrating by parts and replacing $C(g_i)$ by $C(g)$ at a cost $\|C(g_i)-C(g)\|_\infty\|\partial h\|_2^2\to0$ gives $\int\tr(P_g\sigma_0(Q)\,\dd M)=0$ for all symbols, hence $MP_g=0$ and, by Hermitian symmetry, $P_gM=0$. Thus the density of $M$ takes values in Hermitian forms on $\ker P_g(\xi)\otimes\mathbb C$; by Lemma~\ref{lem:kernel}(2) it is carried by gauge arrays off the cone, and on the cone $\trp$ is a nonnegative, $\bt$-independent trace by Lemma~\ref{lem:kernel}(3)--(4). Evenness follows from reality.

Now test the exact equation $S'_{g+h}[v]=0$ on a fixed smooth symmetric tensor $v$. The linear term $S''_g[h,v]$ tends to zero by weak convergence; the quadratic term is $\tfrac12\int\dd_gC_g[v]^{\alpha\beta}_{AB}\partial_\alpha h_A\partial_\beta h_B$ plus terms carrying an undifferentiated factor of $h$ or a derivative of $v$, which vanish; and the Taylor remainder is $O(\|h\|_\infty\|\partial h\|_2^2)$. Hence
\[
 0=-\int G^{ab}(g)v_{ab}\,\dd V_g+\tfrac12\int\tr\big(\dd_g P_g(\xi)[v]\,\dd M\big).
\]
On the cone, \eqref{eq:M5} with $\dd_gq_g[v]=-v_{ab}\xi^a\xi^b$ gives $\tr(\dd_gP_g[v]\,\dd M)=\tfrac12j_g v_{ab}\xi^a\xi^b\trp\dd M$, and off the cone the gauge-valued density pairs to zero by the first step of the proof of \eqref{eq:M5}. Therefore $\int G^{ab}v_{ab}\,\dd V_g=\tfrac14\int j_gv_{ab}\xi^a\xi^b\trp\dd M=\int\xi^a\xi^bv_{ab}\,\dd\mu$, with the exact factor and sign, independently of any cubic estimate.
\end{proof}

Under a chart transition $x=\theta(x')$ with $J=\mathrm D\theta$, $SU=J^\top U J$, and $\Theta(x',\xi')=(\theta(x'),J^{-\top}\xi')$, the principal symbol of an order-two quadratic form $Q$ on $h$ transforms to $|\det J|S^{-\top}(Q\circ\Theta)S^{-1}$; commuting the smooth factors costs order one, which vanishes in the limit. Because $|\det J|j_g(\theta(x'))=j_{g'}(x')$, $S$ preserves the transverse physical pairing, and a unit covector $\xi$ maps to the unit direction of $J^\top\xi$ with homogeneity weight $|J^\top\xi|^2$, the degree-two functional patches across charts on a diagonal subsequence, while the canonical cotangent map preserves $\{q_g,a\}$.

\subsection{Harmonic analysis used throughout}\label{sec:tools}

Besides G\'erard's defect-measure theorem and the principal-symbol calculus for compactly supported classical pseudodifferential operators, used in Section~\ref{sec:stress} and Proposition~\ref{prop:M8}, we use without proof five classical facts: Mikhlin's multiplier theorem (a symbol in $C^\vk(\mathbb R^m\setminus0)$ with $|\partial^\gamma\sigma(\xi)|\le A|\xi|^{-|\gamma|}$ for $|\gamma|\le\vk$ defines an operator on $L^s$, $1<s<\infty$, of norm at most $C_{s,m}A$); the Hardy--Littlewood maximal theorem for $\MM$ on $L^s$, $1<s\le\infty$; Khintchine's inequality; the Riesz--Thorin interpolation theorem on $\sigma$-finite measure spaces; and Lebesgue's differentiation theorem. Every other estimate in the argument is proved here.

Fix a real radial $d\in C^\infty_c(\{\tfrac12\le|\xi|\le2\})$ with the \emph{squared} partition $\sum_{k\in\mathbb Z}d(2^{-k}\xi)^2=1$ for $\xi\ne0$, a real radial lowpass $\varsigma\in C^\infty_c(\mathbb R^m)$ equal to $1$ on $|\xi|\le1$ and $0$ on $|\xi|\ge2$, the telescoping annular profile $\phi=\varsigma-\varsigma(2\,\cdot)$, and a real radial $\tilde d\in C^\infty_c(\{\tfrac1{16}\le|\xi|\le16\})$ equal to $1$ on $\{\tfrac18\le|\xi|\le8\}$. Put $d_k=d(2^{-k}D)$, $S_j=\varsigma(2^{-j}D)$, $P_j=\phi(2^{-j}D)$, $\tilde d_k=\tilde d(2^{-k}D)$, and $\Phi_{k,N}(x)=2^{km}(1+2^k|x|)^{-N}$. For a sequence $(f_k)$ write $\Sq(f_k)=(\sum_k|f_k|^2)^{1/2}$.

\begin{lemma}[Majorants]\label{lem:maj}
\begin{enumerate}
\item If $\Psi(x)=\psi_0(|x|)\ge0$ with $\psi_0$ nonincreasing and $\Psi\in L^1$, then $\Psi*|f|\le\|\Psi\|_1\MM f$ pointwise.
\item If $\sigma\in C^N_c(B(0,R))$, the kernel of $\sigma(2^{-k}D)$ is bounded by $C_{m,N}R^m\|\sigma\|_{C^N}\Phi_{k,N}$.
\item For $j\le k$ and all $x,z$: $|S_jf(z)|\le C(1+2^k|z-x|)^{m+1}\MM f(x)$, and the same holds with $S_j$ replaced by $2^{-j}\partial S_j$.
\item For $a_1$ homogeneous of degree one and smooth off $0$, and $\cA_1=\ii a_1(D)$: the kernel of $\cA_1\tilde d_k$ is bounded by $C_N2^{k(m+1)}(1+2^k|z|)^{-N}$, and $|\cA_1S_jv|\le C2^j\MM v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\Psi=\int_0^\infty\mathbf 1_{\{\Psi>\lambda\}}\,\dd\lambda$; each superlevel set is a centred ball, so Tonelli gives $\Psi*|f|(x)\le\int_0^\infty|\{\Psi>\lambda\}|\,\MM f(x)\,\dd\lambda=\|\Psi\|_1\MM f(x)$. (2) Integrate by parts $N$ times in the Fourier integral and rescale. (3) The kernel of $S_j$ is bounded by $C\Phi_{j,m+1}$; since $1+2^j|x-w|\le(1+2^j|x-z|)(1+2^j|z-w|)$ and $2^j\le2^k$, $\Phi_{j,m+1}(z-w)\le(1+2^k|z-x|)^{m+1}\Phi_{j,m+1}(x-w)$; apply (1). (4) The symbol of $\cA_1\tilde d_k$ is $2^k(\ii a_1\tilde d)(2^{-k}\xi)$; apply (2). For the second claim write $a_1(\xi)\varsigma(2^{-j}\xi)=\sum_{l\le j}2^l(a_1\phi)(2^{-l}\xi)$; the kernels satisfy $|\kappa_l|\le C2^{l(m+1)}(1+2^l|x|)^{-m-2}$, and summing the geometric series separately over $2^l|x|\le1$ and $2^l|x|>1$ gives a total bound $C2^j\Phi_{j,m+1}$; apply (1). No smoothness of $a_1$ at $\xi=0$ is used.
\end{proof}

\begin{lemma}[Square functions]\label{lem:sq}
Let $\chi\in C^\vk_c(\{2^{-L}\le|\xi|\le2^L\})$, $a\in\mathbb R^m$ and $1<s<\infty$. Then
\[
 \Big\|\Big(\sum_{k\in\mathbb Z}\big|(\chi(2^{-k}D)f)(\cdot+2^{-k}a)\big|^2\Big)^{1/2}\Big\|_s\le C_{s,m,L}\|\chi\|_{C^\vk}(1+|a|)^\vk\|f\|_s .
\]
Conversely, if $F_k$ have Fourier support in $\{2^{k-3}\le|\xi|\le2^{k+3}\}$, then $\|\sum_kF_k\|_s\le C_s\|\Sq(F_k)\|_s$.
\end{lemma}

\begin{proof}
For a finite set of $k$ and signs $\epsilon_k$, the symbol $\sum_k\epsilon_ke^{\ii2^{-k}a\cdot\xi}\chi(2^{-k}\xi)$ has at most $2L+1$ nonzero terms at each $\xi$, each with $|\partial^\gamma|\le C(1+|a|)^{|\gamma|}\|\chi\|_{C^\vk}|\xi|^{-|\gamma|}$ because $2^{-k}\le2^L|\xi|^{-1}$ on its support. Mikhlin's theorem bounds the operators uniformly in the signs; Khintchine's inequality pointwise and Fubini over the signs give the square-function bound, and monotone convergence removes finiteness. For the converse, pair $\sum F_k$ with $g\in L^{s'}$, insert $\tilde d_k$ on $g$ (equal to $1$ on the support of $\widehat F_k$), apply Cauchy--Schwarz in $k$ and H\"older, and use the first part at $s'$.
\end{proof}

\begin{lemma}[Vector convolution]\label{lem:vec}
Let $N>m$ and $|K_k(x)|\le C_0\Phi_{k,N}(x)$. Then for $1<s<\infty$, $\|\Sq(K_k*f_k)\|_s\le C_{s,m,N}C_0\|\Sq(f_k)\|_s$.
\end{lemma}

\begin{proof}
For $s=2$ use Young's inequality termwise. For $s>2$, Cauchy--Schwarz in the convolution gives $|K_k*f_k|^2\le\|K_k\|_1|K_k|*|f_k|^2$. Pair with $0\le h\in L^{(s/2)'}$ and use Tonelli and Lemma~\ref{lem:maj}(1): $\int\sum_k(|K_k|*|f_k|^2)h=\sum_k\int|f_k|^2(|\tilde K_k|*h)\le CC_0\int\Sq(f_k)^2\MM h$, with $\tilde K_k(x)=K_k(-x)$. H\"older, the maximal theorem at $(s/2)'<\infty$ and duality in $L^{s/2}$ give the claim. For $1<s<2$, the adjoint family $\overline{K_k(-\cdot)}$ obeys the same hypothesis, so duality with the case $s'>2$ applies.
\end{proof}

\begin{lemma}[Pointwise Sobolev difference]\label{lem:hajlasz}
For $c\in C^1(\mathbb R^m)$ and all $x,y$: $|c(x)-c(y)|\le c_m|x-y|\big(\MM|\partial c|(x)+\MM|\partial c|(y)\big)$.
\end{lemma}

\begin{proof}
For $x=y$ the bound is trivial; otherwise let $\rho=|x-y|>0$ and $\mathcal B=B(x,2\rho)\ni y$ with mean $c_{\mathcal B}$. For any ball $B(y_0,R)$, integrating $\partial c$ along segments from $y_0$ and changing variables gives $|B(y_0,R)|^{-1}\int_{B(y_0,R)}|c(y_0)-c(z)|\,\dd z\le R\,\MM|\partial c|(y_0)$. With $y_0=x$, $R=2\rho$ this bounds $|c(x)-c_{\mathcal B}|$ by $2\rho\MM|\partial c|(x)$; since $\mathcal B\subset B(y,3\rho)$, the same estimate with $y_0=y$, $R=3\rho$ bounds $|c(y)-c_{\mathcal B}|$ by $3(3/2)^m\rho\,\MM|\partial c|(y)$.
\end{proof}

\subsection{The commutator estimate}\label{sec:commutator}

Let $a_1$ be smooth on $\mathbb R^m\setminus0$ and homogeneous of degree one, and let $\cA_1=\ii a_1(D)$ be the exact unsmoothed homogeneous Fourier multiplier, whose symbol is locally bounded and whose kernel is smooth and homogeneous of degree $-m-1$ off the origin. Writing $\mu_\alpha(\xi)=\xi_\alpha a_1(\xi)|\xi|^{-2}$, which is homogeneous of degree zero,
\begin{equation}\label{eq:Adiv}
 \cA_1F=\sum_{\alpha=1}^m\mu_\alpha(D)\partial_\alpha F ,
\end{equation}
so $\|\cA_1F\|_s\le C_s\|\partial F\|_s$ by Mikhlin's theorem. For symbols smooth at the origin the following is a case of the Coifman--Meyer commutator theorem \cite[Th\'eor\`eme~2]{cm}; because $a_1$ is unsmoothed at $\xi=0$, we give a direct Littlewood--Paley proof.

\begin{proposition}[Commutator]\label{prop:M7}
For $c,v\in C^\infty_c(\mathbb R^m)$ and $1<p_1,p_2,p_3<\infty$ with $1/p_3=1/p_1+1/p_2$,
\begin{equation}\label{eq:M7}\tag{M7}
 \|[\cA_1,c]v\|_{p_3}\le C\|\partial c\|_{p_1}\|v\|_{p_2} .
\end{equation}
The same bound holds for $[\chi\cA_1\chi,c]=\chi[\cA_1,c]\chi$ with any real $\chi\in C^\infty_c$, with constant multiplied by $\|\chi\|_\infty^2$.
\end{proposition}

\begin{proof}
Approximating $c$ by $S_Jc$ and $v$ by functions with Fourier support in compact subsets of $\mathbb R^m\setminus0$, using weak compactness in $L^{p_3}$ and lower semicontinuity of the norm, we may assume that $\hat c$ has compact support and $\hat v\in C^\infty_c(\mathbb R^m\setminus0)$, so that all sums below are finite. Since $\varsigma(2^{-j}\xi)=\sum_{i\le j}\phi(2^{-i}\xi)$ for $\xi\ne0$, we have $c=S_{k-3}c+\sum_{j\ge k-2}P_jc$ for every $k$, and splitting the pairs $(j,k)$ into $j\le k-3$, $j\ge k+3$ and $|j-k|\le2$,
\[
 [\cA_1,c]v=\underbrace{\sum_k[\cA_1,S_{k-3}c]P_kv}_{\mathrm I}+\underbrace{\sum_j[\cA_1,P_jc]S_{j-3}v}_{\mathrm{II}}+\underbrace{\sum_{|l|\le2}\sum_j[\cA_1,P_jc]P_{j+l}v}_{\mathrm{III}} .
\]
We write $G=\MM|\partial c|$, so $\|G\|_{p_1}\le C\|\partial c\|_{p_1}$, and use $2^jP_jc=\sum_\alpha\rho^\alpha(2^{-j}D)\partial_\alpha c$ with $\rho^\alpha(\eta)=-\ii\eta_\alpha|\eta|^{-2}\phi(\eta)$, whence $\|\Sq(2^jP_jc)\|_{p_1}+\|\Sq(P_j\partial c)\|_{p_1}\le C\|\partial c\|_{p_1}$ by Lemma~\ref{lem:sq}.

\emph{Term I ($c$ below $v$).} Put $b=S_{k-3}c$ and $u_k=P_kv$. Both $bu_k$ and $u_k$ have Fourier support in $\{2^{k-3}\le|\xi|\le2^{k+3}\}$, where $\tilde d(2^{-k}\cdot)=1$, so with $L_k$ the kernel of $\cA_1\tilde d_k$,
\[
 \mathrm I_k(x)=\int L_k(x-y)\big(b(y)-b(x)\big)u_k(y)\,\dd y .
\]
By the mean value theorem and Lemma~\ref{lem:maj}(3) applied to $\partial c$, $|b(y)-b(x)|\le C|x-y|(1+2^k|x-y|)^{m+1}G(x)$. With $|L_k(z)|\le C2^{k(m+1)}(1+2^k|z|)^{-2m-3}$ from Lemma~\ref{lem:maj}(4) this gives $|\mathrm I_k|\le CG\,(\Phi_{k,m+1}*|u_k|)$. Each $\mathrm I_k$ has Fourier support in $\{2^{k-2}\le|\xi|\le2^{k+2}\}$, so the converse square-function bound, H\"older, Lemma~\ref{lem:vec} and Lemma~\ref{lem:sq} give $\|\mathrm I\|_{p_3}\le C\|G\|_{p_1}\|\Sq(\Phi_{k,m+1}*|P_kv|)\|_{p_2}\le C\|\partial c\|_{p_1}\|v\|_{p_2}$.

\emph{Term II ($c$ above $v$).} Here $\mathrm{II}_j^a=\cA_1(P_jc\,S_{j-3}v)$ and $\mathrm{II}_j^b=P_jc\,\cA_1S_{j-3}v$ both have Fourier support in $\{2^{j-2}\le|\xi|\le2^{j+2}\}$. Using $\cA_1=\cA_1\tilde d_j$ there, $|S_{j-3}v|\le C\MM v$ and $|\cA_1S_{j-3}v|\le C2^j\MM v$ (Lemma~\ref{lem:maj}(4)), we get $|\mathrm{II}^a_j|\le C\Phi_{j,m+1}*(|2^jP_jc|\MM v)$ and $|\mathrm{II}^b_j|\le C|2^jP_jc|\MM v$. The converse square-function bound, Lemma~\ref{lem:vec} and H\"older give $\|\mathrm{II}\|_{p_3}\le C\|\Sq(2^jP_jc)\MM v\|_{p_3}\le C\|\partial c\|_{p_1}\|v\|_{p_2}$.

\emph{Term III (comparable bands).} For fixed $l$, by \eqref{eq:Adiv} and Mikhlin's theorem,
\[
 \Big\|\cA_1\sum_jP_jc\,P_{j+l}v\Big\|_{p_3}\le C\Big\|\sum_j\big(|P_j\partial c|\,|P_{j+l}v|+|2^jP_jc|\,|2^{-j}\partial P_{j+l}v|\big)\Big\|_{p_3},
\]
and $|2^{-j}\partial P_{j+l}v|\le C\Phi_{j+l,m+1}*|P_{j+l}v|$; Cauchy--Schwarz in $j$, H\"older and Lemmas~\ref{lem:sq}--\ref{lem:vec} bound this by $C\|\partial c\|_{p_1}\|v\|_{p_2}$. Finally $|\cA_1P_{j+l}v|\le C2^j\Phi_{j+l,m+1}*|P_{j+l}v|$, so $\sum_jP_jc\,\cA_1P_{j+l}v$ obeys the same bound. The localized statement follows because multiplication by $\chi$ commutes with multiplication by $c$.
\end{proof}

\subsection{A skew probe measures transport}\label{sec:skew}

By density of product symbols on the compact sphere and parity (an even $a_1$ produces an odd bracket $\{q_g,a\}$ annihilated by the even measure $\mu$), it suffices to test $a(x,\xi)=\varphi(x)a_1(\xi)$ with $\varphi\in C^\infty_c$ real and $a_1$ real, odd, smooth away from $\xi=0$, and homogeneous of degree one; general odd $a$ are approximated in $C^1$ on compact sets by finite sums of such products, and $\{q_g,\cdot\}$ is first order with continuous coefficients while $\mu$ is locally finite. With the exact multiplier $\cA_1=\ii a_1(D)$ set
\[
 \cA=\tfrac12\chi_{\mathrm{out}}(\varphi\cA_1+\cA_1\varphi)\chi_{\mathrm{out}}
\]
for a real cutoff $\chi_{\mathrm{out}}\in C^\infty_c$ equal to one near $\supp\varphi$. Because $a_1$ is real and odd, $\cA_1$ is real, and its purely imaginary symbol makes it skew: $\int(\cA_1f)g=-\int f\cA_1g$. Hence $\cA$ is real and skew, $\cA h=O_{L^p}(1)$ by \eqref{eq:Adiv}, and $\cA h\rightharpoonup0$. Keeping $a_1$ unsmoothed at the origin preserves exact dilation invariance, which is used in the rescaled flat lemma below; it costs nothing in \eqref{eq:M7}, whose proof never uses smoothness at $\xi=0$.

Write $\cV_b(U,V,W)$ for the cyclic sum of $\dd C_b[U]^{\alpha\beta}_{AB}\partial_\alpha V_A\partial_\beta W_B$. By the paired symmetry in \eqref{eq:M3} it is symmetric in $(U,V,W)$, and $\int\cV_b(U_1,U_2,U_3)\,\dd x$ is the third variation of the action at a constant metric $b$.

\begin{proposition}[The two variations]\label{prop:M8}
Testing the exact vacuum equation $S'_{g+h}[\cA h]=0$ gives
\begin{equation}\label{eq:M8}\tag{M8}
 0=o(1)+\tfrac12\langle[L_g,\cA]h,h\rangle+\tfrac12\int\cV_{g(x)}(h,h,\cA h)\,\dd x,
\end{equation}
and along the subsequence defining $M$, $\tfrac12\langle[L_g,\cA]h,h\rangle\to-\int\{q_g,a\}\,\dd\mu$.
\end{proposition}

\begin{proof}
Put $\mathfrak h=\cA h\in C^\infty_c$, so $S'_{g+h}[\mathfrak h]=0$. The integrand of the first variation is
\[
 \tfrac12\,\dd C_{g+h}[\mathfrak h](\partial g+\partial h,\partial g+\partial h)+C(g+h)(\partial g+\partial h,\partial\mathfrak h),
\]
and we sort it by total degree in $(h,\partial h)$. \emph{Degree zero} gives $S'_g[\mathfrak h]=-\int G(g)\cdot\mathfrak h\,\dd V_g\to0$ by weak convergence. \emph{Degree one} is $S''_g[h,\mathfrak h]=\langle L_gh,\cA h\rangle$; by symmetry of $L_g$ and skewness of $\cA$, $2\langle L_gh,\cA h\rangle=\langle L_g\cA h,h\rangle-\langle\cA L_gh,h\rangle=\langle[L_g,\cA]h,h\rangle$. \emph{Degree two} contains $\tfrac12\dd C_g[\mathfrak h](\partial h,\partial h)+\dd C_g[h](\partial h,\partial\mathfrak h)=\tfrac12\cV_g(h,h,\mathfrak h)$, using the symmetry $C(X,Y)=C(Y,X)$; the other degree-two terms of the first summand, such as $\dd^2C_g[h,\mathfrak h](\partial g,\partial h)$, carry an undifferentiated factor $h=o_{L^\infty}(1)$ against at most two $L^2$ factors and vanish (the second summand's $O(h^2)$ term against $\partial g$ is absorbed into $\mathfrak c$ below). \emph{Higher degree}: the terms of the first summand carry $|h||\mathfrak h||\partial h|^2$ or more factors of $h$ and are bounded by $\|h\|_\infty\|\mathfrak h\|_p\|\partial h\|_p^2$ on a compact set, which needs $p\ge3$. In the second summand set
\[
 \mathfrak c=C(g+h)-C(g)-\dd C_g[h],
\]
so $\mathfrak c=O(h^2)$, $\mathfrak c$ inherits the paired symmetry, and $\|\partial\mathfrak c\|_{L^3}\le C\|h\|_\infty(1+\|\partial h\|_3)\to0$ on compact sets. The term $\mathfrak c(\partial g,\partial\mathfrak h)$ is integrated by parts once and is $O(\|\partial\mathfrak c\|_3+\|h\|^2_\infty)$. In $\mathfrak c(\partial h,\partial\mathfrak h)$ write $\partial\mathfrak h=\cA\partial h+[\partial,\cA]h$; the commutator has bounded $L^p$ norm and meets $|\mathfrak c|=O(h^2)$. What remains is the untruncated $O(h^2)$ remainder
\[
 \int\mathfrak c^{\alpha\beta}_{AB}\,\partial_\alpha h_A\,(\cA\partial_\beta h)_B\,\dd x=\int X\cdot\mathfrak c\,\cA X\,\dd x,\qquad X=(\partial_\alpha h_A),
\]
where $\mathfrak c$ acts as a symmetric matrix on the paired indices $(\alpha,A)\leftrightarrow(\beta,B)$ and $\cA$ acts componentwise. Skewness of $\cA$ and symmetry of $\mathfrak c$ give $\int X\cdot\cA(\mathfrak cX)=-\int(\cA X)\cdot\mathfrak cX=-\int X\cdot\mathfrak c\cA X$, so
\[
 2\int\mathfrak c\,\partial h\cdot\cA\partial h=\int\partial h\cdot[\mathfrak c,\cA]\partial h,\qquad
 [\mathfrak c,\cA]=\tfrac12\chi_{\mathrm{out}}\big(\varphi[\mathfrak c,\cA_1]+[\mathfrak c,\cA_1]\varphi\big)\chi_{\mathrm{out}} .
\]
After replacing $\mathfrak c$ by $\hat\chi\mathfrak c$ for a cutoff $\hat\chi$ equal to one near $\supp\chi_{\mathrm{out}}$, \eqref{eq:M7} at exponents $(p_1,p_2,p_3)=(3,3,\tfrac32)$ bounds this by $C\|\partial(\hat\chi\mathfrak c)\|_3\|\partial h\|_{L^3}^2=o(1)$. This proves \eqref{eq:M8}.

For the limit, $\cA$ differs from $\tilde\cA=\tfrac12\chi_{\mathrm{out}}(\varphi\tilde\cA_1+\tilde\cA_1\varphi)\chi_{\mathrm{out}}$, with $\tilde\cA_1=\ii(a_1(1-\vartheta))(D)$ and $\vartheta\in C^\infty_c$ even and equal to one near zero, by an operator mapping $L^2$ into every $H^k$; this changes $\langle[L_g,\cA]h,h\rangle=2S''_g[h,\cA h]$ by $O(\|h\|_{H^1}\|h\|_{L^2})\to0$. Now $[\hat\chi L_g\hat\chi,\tilde\cA]$ is a compactly supported pseudodifferential operator of order two whose principal symbol is $\tfrac1\ii\{P_g,\ii\varphi a_1\}=\{P_g,a\}$; the order-one symbol of $\tilde\cA$ is scalar, so no matrix commutator of principal symbols arises. Its pairing converges to $\int\tr(\{P_g,a\}\,\dd M)$. Since $P_g$ depends on $x$ only through $g(x)$, both terms of $\{P_g,a\}=\partial_\xi P_g\cdot\partial_xa-\partial_xP_g\cdot\partial_\xi a$ are derivatives of the symbol of the type in \eqref{eq:M5}, while $M$ is carried by $\ker P_g$. Therefore $\tr(\{P_g,a\}\,\dd M)=-\tfrac12j_g\{q_g,a\}\trp\dd M$ on the cone and zero off it, and $\tfrac12\int\tr(\{P_g,a\}\,\dd M)=-\tfrac14\int j_g\{q_g,a\}\trp\dd M=-\int\{q_g,a\}\,\dd\mu$.
\end{proof}

Vanishing of the cubic integral in \eqref{eq:M8} will therefore complete the proof of Theorem~\ref{thm:main}.

\section{Localization without a pointwise gradient bound}\label{sec:localization}

We reduce the cubic in \eqref{eq:M8} to a flat-background statement on $\mathbb R^m$ for a constant Lorentzian metric $b$.

\begin{lemma}[Flat cubic lemma]\label{lem:flat}
Let $w_i\in C^\infty_c(\mathbb R^m;\Sym)$ be supported in a fixed ball, with $\|w_i\|_\infty\to0$ and $\sup_i\|\partial w_i\|_p<\infty$ for some $p>3$. Assume
\begin{equation}\label{eq:M9}\tag{M9}
 \partial_\alpha\big(C_i^{\alpha\beta}\partial_\beta w_i\big)=F_i,\qquad
 \|F_i\|_{p/2}\le C,\qquad
 \|C_i-C_b\|_\infty+\|\partial C_i\|_p\longrightarrow0,
\end{equation}
where $C_i$ is smooth, $C_{i,AB}^{\alpha\beta}=C_{i,BA}^{\beta\alpha}$, and $C_i$ equals $C_b=C(b)$ outside a fixed ball. Then
\begin{equation}\label{eq:M10}\tag{M10}
 \int\cV_b(w_i,w_i,\cA_1 w_i)\,\dd x\longrightarrow0 .
\end{equation}
\end{lemma}

Lemma~\ref{lem:flat} is proved in Sections~\ref{sec:caps}--\ref{sec:diagonal}. In this section we show that it implies the vanishing of the cubic in \eqref{eq:M8}.

\subsection{Moving the cutoffs}\label{sec:cutoffs}

Work with $h$ cut off on a larger chart, so $\|h\|_\infty\to0$, $\|\partial h\|_p\le C$, and the localized perturbations and cutoffs below are supported in a fixed compact set $\Omega_1$. Call a sequence $\mathcal R_i$ \emph{negligible} if $\|\mathcal R_i\|_{L^{p/(p-2)}(\Omega_1)}\to0$ and $\|\partial\mathcal R_i\|_{L^{p'}(\Omega_1)}$ is bounded, $p'=p/(p-1)$. A negligible sequence contributes $o(1)$ in the third slot of the localized cubic: since $\cV(U,U,\mathcal R)=2\,\dd C[U](\partial U,\partial\mathcal R)+\dd C[\mathcal R](\partial U,\partial U)$,
\[
 \Big|\int\cV_{g(x)}(\zeta h,\zeta h,\mathcal R_i)\Big|\le C\|h\|_\infty\|\partial h\|_p\|\partial\mathcal R_i\|_{p'}+C\|\mathcal R_i\|_{p/(p-2)}\|\partial h\|_p^2\to0 .
\]
For fixed real $\zeta\in C^\infty_c$, \eqref{eq:M7} with $v=h$ and any exponents shows $[\cA_1,\zeta]h\to0$ in every $L^s$, $1<s<\infty$, while $\partial[\cA_1,\zeta]h=[\cA_1,\zeta]\partial h+[\cA_1,\partial\zeta]h$ is bounded in $L^{p_3}$ for every $p_3<p$, in particular in $L^{p'}$; so $[\cA_1,\zeta]h$ is negligible.

\begin{lemma}[Cutoffs]\label{lem:M11}
\begin{enumerate}
\item $\int\cV_{g(x)}(h,h,\cA h)\,\dd x=\int\varphi\,\cV_{g(x)}(h,h,\cA_1h)\,\dd x+o(1)$.
\item For real $\zeta\in C^\infty_c$,
\begin{equation}\label{eq:M11}\tag{M11}
 \int\zeta^3\cV_{g(x)}(h,h,\cA_1 h)\,\dd x
 =\int\cV_{g(x)}(\zeta h,\zeta h,\cA_1(\zeta h))\,\dd x+o(1).
\end{equation}
\item $\varphi=\zeta_1^3-\zeta_2^3$ with $\zeta_1=\chi_0(\kappa_0+\varphi)^{1/3}$, $\zeta_2=\chi_0\kappa_0^{1/3}$, for a constant $\kappa_0>\|\varphi\|_\infty$ and $\chi_0\in C^\infty_c$ equal to one near $\supp\varphi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Using $\chi_{\mathrm{out}}\varphi=\varphi$,
\[
 \cA h-\varphi\cA_1 h=\tfrac12\chi_{\mathrm{out}}[\cA_1,\varphi]h+\tfrac12\varphi\cA_1((\chi_{\mathrm{out}}-1)h).
\]
The first term is negligible. The second has kernel $\tfrac12\varphi(x)K_{a_1}(x-y)(\chi_{\mathrm{out}}(y)-1)$ with $|x-y|$ bounded below on its support, where $K_{a_1}$ is smooth with $|\partial^\gamma K_{a_1}(z)|\le C_\gamma|z|^{-m-1-|\gamma|}$; it tends to zero with one derivative uniformly. Then $\cV(h,h,\varphi\cA_1h)=\varphi\cV(h,h,\cA_1h)+2\dd C[h](\partial h,(\partial\varphi)\cA_1h)$, and the last term is $O(\|h\|_\infty\|\partial h\|_2\|\cA_1h\|_2)$.

(2) Expand $\partial(\zeta h)=\zeta\partial h+h\partial\zeta$ and $\cA_1(\zeta h)=\zeta\cA_1h+[\cA_1,\zeta]h$, the latter negligible. The product of the leading terms is $\zeta^3\cV(h,h,\cA_1h)$. A term with one factor $h\partial\zeta$ and no derivative on the third slot is $O(\|h\|_\infty\|\partial h\|_2\|\cA_1h\|_2)$. The term $2\dd C[\zeta h](h\partial\zeta,\zeta\partial\cA_1h)$ has two undifferentiated factors of $h$; integrating by parts once moves the derivative onto $\zeta^2h^2\partial\zeta$ times smooth coefficients and bounds it by $C\|h\|_\infty(\|h\|_\infty+\|\partial h\|_p)\|\cA_1h\|_{p'}\to0$. (3) Direct, since $\kappa_0+\varphi>0$.
\end{proof}

By (1) and (3), $\int\cV_{g(x)}(h,h,\cA h)=I_i(\zeta_1)-I_i(\zeta_2)+o(1)$, where $I_i(\zeta)=\int\zeta^3\cV_{g(x)}(h,h,\cA_1h)\,\dd x$. It therefore suffices to show $I_i(\zeta)\to0$ for every real $\zeta\in C^\infty_c$.

\subsection{Freezing the smooth background}\label{sec:freezing}

\paragraph{The partition.}
For $0<\rho\le1$ take centres $x_j\in\rho(2\sqrt m)^{-1}\mathbb Z^m$ and $\psi_0\in C^\infty_c(B(0,1))$ with $0\le\psi_0\le1$ and $\psi_0=1$ on $B(0,\tfrac12)$. With $\psi_j=\psi_0((\cdot-x_j)/\rho)$ and $\Sigma=\sum_j\psi_j^3\ge1$, the bumps $\eta_j=\psi_j\Sigma^{-1/3}$ satisfy
\[
 \textstyle\sum_j\eta_j^3=1,\qquad \supp\eta_j\subset B(x_j,\rho),\qquad \rho^{|\gamma|}|\partial^\gamma\eta_j|\le C_\gamma,
\]
and the doubled balls $B(x_j,2\rho)$ have overlap bounded by $C(m)$. Keep the $j$ with $\eta_j\zeta\ne0$, and put $\zeta_j=\eta_j\zeta$. Since $\zeta^3=\sum_j\zeta_j^3$, \eqref{eq:M11} applied to the finitely many $\zeta_j$ at fixed $\rho$ gives
\[
 I_i(\zeta)=\sum_j\int\cV_{g(x)}(\zeta_jh,\zeta_jh,\cA_1(\zeta_jh))\,\dd x+e_i(\rho),\qquad e_i(\rho)\xrightarrow[i\to\infty]{}0\ \text{for each fixed }\rho.
\]

\paragraph{Rescaling and per-ball energy.}
For $x=x_j+\rho y$ put
\[
 w_{ij}(y)=\rho^{-1}(\zeta_jh)(x_j+\rho y),\qquad
 E_{ij}=1+\avg_{B(x_j,2\rho)}|\partial h|^p+\rho^{p/2}\avg_{B(x_j,2\rho)}|F_i|^{p/2}.
\]
Bounded overlap gives $\sum_j\rho^mE_{ij}\le C_1$ uniformly in $i$ and $\rho\le1$, since $\sum_j\rho^m\le C|\Omega_1|$, $\sum_j\rho^m\avg|\partial h|^p\le C\|\partial h\|_p^p$ and $\sum_j\rho^m\rho^{p/2}\avg|F_i|^{p/2}\le C\rho^{p/2}\|F_i\|_{p/2}^{p/2}$. Including the forcing in $E_{ij}$ avoids any inference about its average on an individual shrinking ball from its global norm. When $\|h\|_\infty\le\rho$, $\|\partial_yw_{ij}\|_p^p=\rho^{-m}\int_{B(x_j,\rho)}|\zeta_j\partial h+h\partial\zeta_j|^p\le C_2E_{ij}$.

By exact degree-one homogeneity of $\cA_1$, $(\cA_1(\zeta_jh))(x_j+\rho y)=(\cA_1w_{ij})(y)$ and $\partial_x=\rho^{-1}\partial_y$, so each localized cubic equals $\rho^m\widetilde I_{ij}$ with
\[
 \widetilde I_{ij}=\int\cV_{g(x_j+\rho y)}(w_{ij},w_{ij},\cA_1w_{ij})\,\dd y,\qquad
 \widetilde I^0_{ij}=\int\cV_{g(x_j)}(w_{ij},w_{ij},\cA_1w_{ij})\,\dd y .
\]

\begin{lemma}[Rescaled cubic]\label{lem:cubic}
For $w\in C^\infty_c(B(0,1);\Sym)$ and $0<\rho\le1$, $|\widetilde I(w)|\le C_0\|\partial w\|_3^3$ and $|\widetilde I(w)-\widetilde I^0(w)|\le C_0\rho\|\partial w\|_3^3$, with $C_0$ depending on $m$, $a_1$, $\|g\|_{C^2(\Omega_1)}$ and $\|g^{-1}\|_{L^\infty(\Omega_1)}$.
\end{lemma}

\begin{proof}
The term $\dd C[\cA_1w](\partial w,\partial w)$ is bounded by $C\|\cA_1w\|_3\|\partial w\|_3^2\le C\|\partial w\|_3^3$ by \eqref{eq:Adiv}. The other two terms of $\cV$ are equal and equal $\int X\cdot\mathfrak c\,\cA_1X$ with $X=\partial w$ and $\mathfrak c=\dd C_{g(x_j+\rho y)}[w]$, pointwise symmetric under the paired exchange. Skewness gives $2\int X\cdot\mathfrak c\cA_1X=\int X\cdot[\mathfrak c,\cA_1]X$, bounded by \eqref{eq:M7} at $(3,3,\tfrac32)$ by $C\|\partial\mathfrak c\|_3\|X\|_3^2$, and $\|\partial\mathfrak c\|_3\le C(\rho\|w\|_3+\|\partial w\|_3)\le C\|\partial w\|_3$ by Poincar\'e's inequality on $B(0,1)$. For the freezing estimate repeat the argument with $\mathfrak c$ replaced by $(\dd C_{g(x_j+\rho y)}-\dd C_{g(x_j)})[w]$, which is $O(\rho|w|)$ with gradient $O(\rho(|w|+|\partial w|))$ on $B(0,1)$.
\end{proof}

\paragraph{Bad balls.}
Fix a threshold $\Upsilon\ge1$. By Lemma~\ref{lem:cubic} and $\|\partial w\|_3\le C\|\partial w\|_p$ on $B(0,1)$, $|\widetilde I_{ij}|\le C_0'E_{ij}^{3/p}$, and therefore, for $p>3$,
\[
 \sum_{j:\,E_{ij}>\Upsilon}\rho^m|\widetilde I_{ij}|\le C_0'\sum_{E_{ij}>\Upsilon}\rho^mE_{ij}\Big(\frac{E_{ij}}{\Upsilon}\Big)^{3/p-1}\Upsilon^{3/p-1}\le C_0'C_1\Upsilon^{3/p-1}.
\]

\paragraph{Good balls and the order of limits.}
For $E_{ij}\le\Upsilon$, Lemma~\ref{lem:cubic} gives $|\widetilde I_{ij}-\widetilde I^0_{ij}|\le C\rho\Upsilon^{3/p}$. With $C_3=\sup_\rho\sum_j\rho^m<\infty$ and $\Gamma(\rho,\Upsilon)=\limsup_{i\to\infty}\max\big(\{0\}\cup\{|\widetilde I^0_{ij}|:E_{ij}\le\Upsilon\}\big)$ we obtain, for each fixed $\rho$ and $\Upsilon$,
\begin{equation}\label{eq:quant}
 \limsup_{i\to\infty}|I_i(\zeta)|\le C_0'C_1\Upsilon^{3/p-1}+C\rho\Upsilon^{3/p}+C_3\Gamma(\rho,\Upsilon).
\end{equation}
The limits are taken in the following order: $i\to\infty$ at fixed $\rho$ and fixed $\Upsilon$ (so $\|h\|_\infty/\rho\to0$ and every fixed-cutoff error $e_i(\rho)$ vanishes); then $\rho\to0$ at fixed $\Upsilon$, using the claim below; and finally $\Upsilon\to\infty$, which removes the bad balls at the cost $O(\Upsilon^{3/p-1})$. This last step is where $p>3$ is used.

\begin{proposition}[Good balls]\label{prop:good}
If Lemma~\ref{lem:flat} holds, then $\lim_{\rho\to0}\Gamma(\rho,\Upsilon)=0$ for each $\Upsilon\ge1$. Consequently $I_i(\zeta)\to0$, and the cubic in \eqref{eq:M8} vanishes.
\end{proposition}

\begin{proof}
Suppose instead that there are $\Upsilon$, $\varepsilon>0$ and $\rho_n\downarrow0$ with $\Gamma(\rho_n,\Upsilon)>\varepsilon$. Choose inductively $i_n>i_{n-1}$ with $\|h_{i_n}\|_\infty\le\rho_n^2$ and $\sup_{\Omega_1}|C(g_{i_n})-C(g)|\le1/n$, and an index $j_n$ with $E_{i_nj_n}\le\Upsilon$ and $|\widetilde I^0_{i_nj_n}|>\varepsilon$. Passing to a subsequence, $g(x_{j_n})\to b$, a constant Lorentzian metric. Put $w_n=w_{i_nj_n}$, $\psi_n(y)=\zeta_{j_n}(x_{j_n}+\rho_ny)$ and, with $\vartheta_0\in C^\infty_c(B(0,2))$ equal to one on $B(0,1)$,
\[
 C_n=C_b+\vartheta_0\big(C(g_{i_n}(x_{j_n}+\rho_n\,\cdot))-C_b\big).
\]
We check every clause of \eqref{eq:M9}. The functions $w_n$ are smooth and supported in $B(0,1)$, with $\|w_n\|_\infty\le\|\zeta\|_\infty\|h_{i_n}\|_\infty/\rho_n\le\|\zeta\|_\infty\rho_n\to0$ and $\|\partial w_n\|_p\le C_2^{1/p}\Upsilon^{1/p}$. The coefficients $C_n$ have the paired symmetry, equal $C_b$ off $B(0,2)$, and satisfy $\|C_n-C_b\|_\infty\le1/n+C\rho_n+C|g(x_{j_n})-b|\to0$ and
\[
 \|\partial_yC_n\|_p\le C\rho_n\big(1+\rho_n^{-m/p}\|\partial h_{i_n}\|_{L^p(B(x_{j_n},2\rho_n))}\big)+C\sup_{B(x_{j_n},2\rho_n)}|C(g_{i_n})-C_b|\le C\rho_n\Upsilon^{1/p}+o(1).
\]
Because $\supp w_n\subset B(0,1)$, where $C_n$ is unmodified, the divergence equation holds globally on $\mathbb R^m$ with
\[
 F_n(y)=\rho_n\Big[\zeta_{j_n}F_{i_n}+(\partial_\alpha\zeta_{j_n})C^{\alpha\beta}(g_{i_n})\partial_\beta h+\partial_\alpha\big(C^{\alpha\beta}(g_{i_n})\,h\,\partial_\beta\zeta_{j_n}\big)\Big]_{x=x_{j_n}+\rho_ny}.
\]
The two cutoff cross terms are kept separate: exchanging $\alpha$ and $\beta$ also exchanges the field indices, so they cannot be combined. The first term obeys
\[
 \|\rho_n\zeta_{j_n}F_{i_n}(x_{j_n}+\rho_n\cdot)\|_{L^{p/2}(\dd y)}\le C\Big(\rho_n^{p/2}\avg_{B(x_{j_n},2\rho_n)}|F_{i_n}|^{p/2}\Big)^{2/p}\le C\Upsilon^{2/p},
\]
precisely because the forcing was included in $E_{ij}$. The second is $\le C|\partial h|(x)$ in size since $\rho|\partial\zeta_j|\le C$, hence $O(\Upsilon^{1/p})$ in $L^{p/2}(\dd y)$. The third expands into $\rho|\partial C(g_i)||h||\partial\zeta_j|+\rho|\partial h||\partial\zeta_j|+\rho|h||\partial^2\zeta_j|$, bounded by $C(1+|\partial h|)\|h\|_\infty+C|\partial h|+C\|h\|_\infty/\rho$, which is $O(\Upsilon^{1/p})+o(1)$ in $L^{p/2}(\dd y)$. Thus \eqref{eq:M9} holds and Lemma~\ref{lem:flat} gives $\int\cV_b(w_n,w_n,\cA_1w_n)\to0$. The argument of Lemma~\ref{lem:cubic} with the constant coefficient difference $\dd C_{g(x_{j_n})}-\dd C_b=O(|g(x_{j_n})-b|)$ gives $|\widetilde I^0_{i_nj_n}-\int\cV_b(w_n,w_n,\cA_1w_n)|\le C|g(x_{j_n})-b|\Upsilon^{3/p}\to0$, contradicting $|\widetilde I^0_{i_nj_n}|>\varepsilon$.

Inserting $\Gamma(\rho,\Upsilon)\to0$ into \eqref{eq:quant} and then letting $\Upsilon\to\infty$ gives $\limsup_i|I_i(\zeta)|=0$.
\end{proof}

\section{Cap interpolation and the comparable-frequency sector}\label{sec:caps}

From now on we are in the setting of Lemma~\ref{lem:flat}, with constant Lorentzian $b$. Set $w=w_i$ and $u=\Lambda w$. By Mikhlin's theorem, $u$ is bounded in $L^s$ for $1<s\le p$, with $\|u\|_s\le C\|\partial w\|_s$, and $\|w_i\|_s\to0$ for every finite $s$ because the supports are fixed. Put $B_i=C_i-C_b$.

\subsection{The normalized principal equation}\label{sec:principal}

\begin{proposition}\label{prop:M12}
\begin{equation}\label{eq:M12}\tag{M12}
 P_b(\hD)u\longrightarrow0\qquad\text{in }L^3(\mathbb R^m).
\end{equation}
\end{proposition}

\begin{proof}
Since $P_b(D)w=C_b^{\alpha\beta}D_\alpha D_\beta w=-\partial_\alpha(C_b^{\alpha\beta}\partial_\beta w)=-F_i+\partial_\alpha(B_i^{\alpha\beta}\partial_\beta w)$ and $P_b(\hD)u=\Lambda^{-1}P_b(D)w$, splitting at the lowpass $S_{j_0}$ gives $P_b(\hD)u=X_0+X_1+X_2$ with
\[
 X_0=S_{j_0}\Lambda^{-1}P_b(D)w,\qquad X_1=-(1-S_{j_0})\Lambda^{-1}F_i,\qquad X_2=(1-S_{j_0})\Lambda^{-1}\partial_\alpha(B_i^{\alpha\beta}\partial_\beta w).
\]
The symbol of $X_0$ is $2^{j_0}$ times a rescaled compactly supported function homogeneous of degree one near the origin, whose kernel is integrable, so $\|X_0\|_3\le C2^{j_0}\|w_i\|_3$. The symbol of $X_2$ is a Mikhlin multiplier uniformly in $j_0$ applied to $B_i\partial w$, so $\|X_2\|_3\le C\|B_i\|_\infty\|\partial w\|_3$ and $\|X_2\|_p\le C$. The symbol $(1-\varsigma(\xi))|\xi|^{-1}$ has an integrable kernel, so $\|X_1\|_\sigma\le C2^{-j_0}\|F_i\|_\sigma$ for every $1\le\sigma\le\infty$. If $p\ge6$, use $\sigma=3$ and the fixed support of $F_i$. If $3<p<6$, then $\|X_1\|_{p/2}\le C2^{-j_0}$ and $\|X_1\|_p\le\|P_b(\hD)u\|_p+\|X_0\|_p+\|X_2\|_p\le C$, and H\"older interpolation with $\theta=p/3-1\in(0,1)$, $\tfrac13=\tfrac{\theta}{p/2}+\tfrac{1-\theta}{p}$, gives $\|X_1\|_3\le C2^{-j_0\theta}$. Hence $\limsup_i\|P_b(\hD)u_i\|_3\le C2^{-j_0\min(1,\theta)}$ for every $j_0$, and we let $j_0\to\infty$. The argument does not invert the Einstein symbol.
\end{proof}

\subsection{Trilinear forms and the shell count}\label{sec:trilinear}

Using $\hat f(\xi)=\int e^{-\ii x\cdot\xi}f(x)\,\dd x$, normalize trilinear forms on $\xi_3=-\xi_1-\xi_2$ against $(2\pi)^{-2m}\,\dd\xi_1\,\dd\xi_2$ without complex conjugation,
\[
 \Lambda_\sigma(f_1,f_2,f_3)=(2\pi)^{-2m}\iint\sigma(\xi_1,\xi_2)\hat f_1(\xi_1)\hat f_2(\xi_2)\hat f_3(-\xi_1-\xi_2)\,\dd\xi_1\,\dd\xi_2,
\]
so that the symbol $1$ yields $\int f_1f_2f_3\,\dd x$. For an invertible linear map $\mathsf L$ and $f^{\mathsf L}=f\circ\mathsf L^{-\top}$, one has $\Lambda_{\sigma(\mathsf L\cdot,\mathsf L\cdot)}(f_1^{\mathsf L},f_2^{\mathsf L},f_3^{\mathsf L})=|\det\mathsf L|\Lambda_\sigma(f_1,f_2,f_3)$ and $\|f^{\mathsf L}\|_3=|\det\mathsf L|^{1/3}\|f\|_3$; hence the norm of $\Lambda_\sigma$ on $L^3\times L^3\times L^3$ is invariant under common linear changes of the frequency variables. All bounds below are on $L^3\times L^3\times L^3$.

\begin{lemma}[Three trilinear bounds]\label{lem:tri}
Recall $\vk=\lfloor m/2\rfloor+1$ and $N_0=2m+2\vk+1$.
\begin{enumerate}
\item \emph{Comparable bands.} If $\sigma$ vanishes unless all pairwise ratios $|\xi_a|/|\xi_b|$ are at most $2^L$, and $|\partial^\gamma_{\xi_1}\partial^{\gamma'}_{\xi_2}\sigma|\le A|\xi_1|^{-|\gamma|}|\xi_2|^{-|\gamma'|}$ for $|\gamma|+|\gamma'|\le N_0$, then $|\Lambda_\sigma|\le C_m(2L+5)A$.
\item \emph{Separated errors.} If $\sigma=\sum_k\sum_{l\le k-K'}2^{l-k}\rho_{k,l}(2^{-l}\xi_a,2^{-k}\xi_b)$ for a pair of distinct slots $(a,b)$, with $\rho_{k,l}$ supported in $\{\tfrac12\le|z|\le2\}\times\{\tfrac12\le|y|\le2\}$ and $\|\rho_{k,l}\|_{C^{N_0}}\le B$, then $|\Lambda_\sigma|\le C_mB2^{-K'}$.
\item \emph{Separated leading term.} For $\Phi\in C^{N_0}(\mathbb S^{m-1}\times\mathbb S^{m-1})$ let
\[
 \sigma_{K,\Phi}(\xi_1,\xi_2)=\sum_k\varsigma(2^{K-k}\xi_1)\,\Phi(\widehat\xi_1,\widehat\xi_2)\,d(2^{-k}\xi_2)\,d(2^{-k}\xi_3).
\]
Then $|\Lambda_{\sigma_{K,\Phi}}|\le C_m\|\Phi\|_{C^{N_0}}$ uniformly in $K$. For product tests $\Phi=f\otimes r$ the bound is $C\|f(\hD)\|_{3\to3}\|r(\hD)\|_{3\to3}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Decompose $\sigma=\sum_{|n'|\le L+2}\sum_k\sigma\,d(2^{-k}\xi_1)^2d(2^{-k-n'}\xi_2)^2$ and rescale, $\rho_{k,n'}(z,y)=\sigma(2^kz,2^{k+n'}y)d(z)d(y)$; by the hypothesis, $\|\rho_{k,n'}\|_{C^{N_0}}\le CA$ uniformly, with support in $\{|(z,y)|\le3\}$. Expand in Fourier series on $[-\pi,\pi]^{2m}$, $\rho_{k,n'}=\sum_{\mathbf n\in\mathbb Z^{2m}}c^{k,n'}_{\mathbf n}e^{\ii(\mathbf n_1\cdot z+\mathbf n_2\cdot y)}$; integrating by parts $N_0$ times in a coordinate of $\mathbf n$ of largest modulus gives $|c_{\mathbf n}|\le CA(1+\|\mathbf n\|_\infty)^{-N_0}$. Each term is a product of two translated annular pieces against the bare third input; by Cauchy--Schwarz in $k$, H\"older and Lemma~\ref{lem:sq}, it costs $C(1+|\mathbf n_1|)^\vk(1+|\mathbf n_2|)^\vk|c_{\mathbf n}|$. The $\ell^\infty$-shell $\|\mathbf n\|_\infty=\varpi$ in $\mathbb Z^{2m}$ has at most $C(1+\varpi)^{2m-1}$ points, so the shell contributes
\[
 CA(1+\varpi)^{2m-1+2\vk-N_0}=CA(1+\varpi)^{-2},
\]
which is summable in $\varpi$. Sum over the $2L+5$ values of $n'$. (2) Write $l=k-K'-n''$ with $n''\ge0$ and argue as in (1) at each fixed gap, with separate rescalings $z=2^{-l}\xi_a$, $y=2^{-k}\xi_b$. Multiply the periodic expansion by fixed smooth annular cutoffs in $z$ and $y$ equal to one on the two annuli and supported inside the period box. This excludes the other periodic copies and permits the same translated square-function estimate. The shell count is unchanged, and $\sum_{n''\ge0}2^{-K'-n''}=2^{1-K'}$. (3) For product tests, $\sum_k|S_{k-K}f(\hD)f_1||d_kr(\hD)f_2||d_kf_3|\le C\MM(f(\hD)f_1)\Sq(d_kr(\hD)f_2)\Sq(d_kf_3)$, because $\sup_j|S_jg|\le C\MM g$ uniformly in $K$ (Lemma~\ref{lem:maj}); apply H\"older, the maximal theorem and Lemma~\ref{lem:sq}. For joint tests, extend $\Phi$ to $\mathbb R^{2m}$ by $E\Phi(x,y)=\Phi(\widehat x,\widehat y)\vartheta_1(|x|)\vartheta_1(|y|)$ with $\vartheta_1\in C^\infty_c((\tfrac12,2))$ equal to one near $1$, expand in Fourier series in $2m$ variables, and use $\|e^{\ii\mathbf p\cdot\hD}\|_{3\to3}\le C(1+|\mathbf p|)^\vk$; the same shell count closes the sum.
\end{proof}

\subsection{Spherical caps}\label{sec:capsub}

For $0<\delta\le1/100$ let $\{\omega_\gamma\}_{\gamma\in\Gamma_\delta}$ be a maximal $\delta$-separated subset of $\mathbb S^{m-1}$, so $N_\delta=\#\Gamma_\delta\le C_m\delta^{-(m-1)}$, and let $\{\chi_\gamma\}$ be a smooth partition of unity on $\mathbb S^{m-1}$ with $\supp\chi_\gamma\subset\{|\omega-\omega_\gamma|\le2\delta\}$ and $|\partial^a\chi_\gamma|\le C_a\delta^{-a}$. Every point lies in at most $C_m$ of the enlarged caps $\{|\omega-\omega_\gamma|\le8\delta\}$. A \emph{$\delta$-cap function} is a function on $\mathbb S^{m-1}$ supported in such an enlarged cap whose derivatives of order $a$ are $O(\delta^{-a})$.

\begin{lemma}[Uniform cap multipliers]\label{lem:capmult}
For $1<s<\infty$, every $\delta$-cap function $\chi$ satisfies $\|\chi(\hD)\|_{L^s\to L^s}\le C_s$ uniformly in $\delta$ and in the centre (with $C_s$ depending only on $s$, $m$, and the implied derivative constants of the $\delta$-cap class). If moreover $g$ is smooth on $\mathbb S^{m-1}$ and vanishes to order $k\in\{1,2\}$ at a point within $8\delta$ of the centre, then $\|(g\chi)(\hD)\|_{L^s\to L^s}\le C_s\|g\|_{C^{\vk+k}}\delta^k$.
\end{lemma}

\begin{proof}
Rotate the centre to $\mathbf e_1$. On the cap $\xi_1>\tfrac12|\xi|$, so $\chi(\widehat\xi)=\tilde\chi(\xi'/\xi_1)$ for $\xi_1>0$ (and $0$ for $\xi_1\le0$) with $\tilde\chi$ supported in $\{|\theta|\le C\delta\}$ and $|\partial^\gamma\tilde\chi|\le C\delta^{-|\gamma|}$. With $\mathsf A_\delta=\mathrm{diag}(1,\delta,\dots,\delta)$ we have $\chi(\widehat{\mathsf A_\delta\eta})=\tilde\chi(\delta\eta'/\eta_1)$ for $\eta_1>0$ (and $0$ for $\eta_1\le0$), a degree-zero symbol supported in the fixed cone $\{|\eta'|\le C\eta_1,\ \eta_1>0\}$ with $\delta$-independent derivative bounds on the unit sphere. Mikhlin's theorem applies to it, and $L^s$ multiplier norms are invariant under invertible linear changes of the frequency variable. For the second claim, Taylor's formula at the zero of $g$ gives $|\partial^\beta g|\le C\|g\|_{C^{\vk+k}}\delta^{\max(k-|\beta|,0)}$ on the cap for $|\beta|\le\vk$. Thus
\[
 \delta^{|\alpha|}\|\partial^\alpha(g\chi)\|_\infty
 \le C_\alpha\delta^k\|g\|_{C^{\vk+k}},\qquad |\alpha|\le\vk .
\]
These are all the scaled derivatives required in the preceding Mikhlin estimate.
\end{proof}

\begin{proposition}[Cap interpolation]\label{prop:M13}
For every finite $q>3$ and $f\in L^3$,
\begin{equation}\label{eq:M13}\tag{M13}
 \sum_{\gamma\in\Gamma_\delta}\|\chi_\gamma(\hD)f\|_3^3\le C_q N_\delta^{1/(q-2)}\|f\|_3^3\le C_q'\delta^{-(m-1)/(q-2)}\|f\|_3^3 .
\end{equation}
The same holds for any family of $\delta$-cap functions with $\delta$-separated centres in place of $\{\chi_\gamma\}$.
\end{proposition}

\begin{proof}
Let $Y=\Gamma_\delta\times\mathbb R^m$ with counting times Lebesgue measure, and $\mathcal Tf=(\chi_\gamma(\hD)f)_\gamma$. By Plancherel and bounded overlap, $\|\mathcal Tf\|_{L^2(Y)}\le C\|f\|_2$. By Lemma~\ref{lem:capmult}, $\|\mathcal Tf\|_{L^q(Y)}^q=\sum_\gamma\|\chi_\gamma(\hD)f\|_q^q\le N_\delta C_q^q\|f\|_q^q$. The two definitions of $\mathcal T$ agree on $L^2\cap L^q$. Riesz--Thorin with $\tfrac13=\tfrac{1-\theta}2+\tfrac\theta q$, that is $\theta=\tfrac{q}{3(q-2)}\in(0,1)$ precisely because $q>3$, gives $\|\mathcal Tf\|_{L^3(Y)}\le C(C_qN_\delta^{1/q})^\theta\|f\|_3$; cubing, $3\theta/q=1/(q-2)$.
\end{proof}

The interpolation acts on the operator $\mathcal T$, not on the fields: no $L^q$ bound on $w_i$, $u_i$ or their derivatives is assumed or used, and $q$ is chosen freely afterwards. With $q>m+1$, the loss $\delta^{-(m-1)/(q-2)}$ is beaten by a single factor of $\delta$.

\begin{lemma}[Cap-localized forms]\label{lem:caploc}
\begin{enumerate}
\item \emph{Comparable.} Let $\sigma$ satisfy the hypothesis of Lemma~\ref{lem:tri}(1) with constant $A$, and let $\chi^{(1)},\chi^{(2)},\chi^{(3)}$ be $\delta$-cap functions about $\epsilon_1l,\epsilon_2l,\epsilon_3l$ for a unit vector $l$ and signs $\epsilon_j$. Then $\tau=\sigma\prod_j\chi^{(j)}(\widehat\xi_j)$ satisfies $|\Lambda_\tau(f_1,f_2,f_3)|\le C_LA\prod_j\|\tilde\chi^{(j)}(\hD)f_j\|_3$ uniformly in $\delta$, for any $\delta$-cap functions $\tilde\chi^{(j)}$ equal to one on $\supp\chi^{(j)}$. If one factor is replaced by $g\chi^{(j)}$ with $g$ vanishing to order $k$ at a point within $8\delta$ of its centre, the bound acquires a factor $\delta^k\|g\|_{C^{\vk+k}}$.
\item \emph{Separated.} If $2^{3-K}\le\delta$ and $\Phi$ is supported in $\{|e-\omega_\gamma|\le2\delta\}\times\{|n-\omega_{\gamma'}|\le2\delta\}$ with $\delta$-rescaled $C^{N_0}$ norm $\mathfrak B$ (derivatives in the angular coordinates of both caps, each multiplied by $\delta$), then
\[
 |\Lambda_{\sigma_{K,\Phi}}(f_1,f_2,f_3)|\le C\mathfrak B\,\|\chi^\sharp_\gamma(\hD)f_1\|_3\,\|\chi^\sharp_{\gamma'}(\hD)f_2\|_3\,\|\chi^\flat_{\gamma'}(\hD)f_3\|_3,
\]
where $\chi^\sharp_\gamma$ is a $\delta$-cap function equal to one on $\{|\omega-\omega_\gamma|\le7\delta\}$ and $\chi^\flat_{\gamma'}(\omega)=\chi^\sharp_{\gamma'}(-\omega)$, with $C$ independent of $\delta,\gamma,\gamma',K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\tau=\tau\prod_j\tilde\chi^{(j)}(\widehat\xi_j)$, $\Lambda_\tau(f)=\Lambda_\tau(\tilde\chi^{(1)}(\hD)f_1,\tilde\chi^{(2)}(\hD)f_2,\tilde\chi^{(3)}(\hD)f_3)$. Apply the common linear change $\xi=\mathsf A_\delta\eta$ (after rotating $l$ to $\mathbf e_1$). On the support, $|\eta'_j|\le C|\eta_{j,1}|$, so $|\mathsf A_\delta\eta_j|\simeq|\eta_j|$; each $\eta'$-derivative of $\sigma(\mathsf A_\delta\cdot)$ carries a factor $\delta\le1$, the cap functions become fixed-aperture cone multipliers, and the transformed symbol satisfies the hypothesis of Lemma~\ref{lem:tri}(1) with ratio bound $L+O(1)$ and constant $C A$, independently of $\delta$. Apply Lemma~\ref{lem:tri}(1) and the invariance of the form norm. For the vanishing factor, take a smooth cutoff $\eta$ equal to one on $\supp\chi^{(j)}$ and supported in the concentric cap of radius $9\delta$, with the same scaled derivative bounds. Apply the estimate just proved to the original symbol with $f_j$ replaced by $(g\eta)(\hD)f_j$. Lemma~\ref{lem:capmult} applied to $\tilde\chi^{(j)}(\hD)f_j$ gives the extra factor, since enlarging the fixed cap radius from $8\delta$ to $9\delta$ changes only the constants. (2) The form depends on $\hat f_1$ only at $\lambda=\xi_1$ with $\widehat\lambda$ in the first cap and on $\hat f_3$ only at $-(\lambda+\nu)$, where $|\lambda|\le2^{k-K+1}$, $|\nu|\ge2^{k-1}$ and
\[
 |\widehat{\nu+\lambda}-\widehat\nu|\le\frac{2|\lambda|}{|\nu|}\le2^{3-K}\le\delta ,
\]
so $-\widehat{(\lambda+\nu)}$ lies within $3\delta$ of $-\omega_{\gamma'}$; hence we may insert $\chi^\sharp_\gamma(\hD)$, $\chi^\sharp_{\gamma'}(\hD)$ and the enlarged opposite third cap $\chi^\flat_{\gamma'}(\hD)$ without changing the pairing. Expand the $\delta$-rescaled $\Phi$ in a Fourier series in the $2(m-1)$ rescaled angular coordinates; the exponentials, multiplied by a cutoff equal to one on the support, are $\delta$-cap functions with constants $C(1+|\mathbf n|)$ per derivative, so by Lemma~\ref{lem:capmult} and the product case of Lemma~\ref{lem:tri}(3) each term costs $C(1+|\mathbf n_1|)^\vk(1+|\mathbf n_2|)^\vk|c_{\mathbf n}|$, and $N_0>2(m-1)+2\vk$ makes the series converge.
\end{proof}

\subsection{The cubic on the frequency plane}\label{sec:cubicplane}

Let $I_i$ denote the cubic integral in \eqref{eq:M10}. Differentiating the constant-coefficient action three times cancels the factor $\tfrac12$ in \eqref{eq:M3} against the two differentiated slots, giving the vertex
\[
 \widehat\cV_b(\xi;U_1,U_2,U_3)=\sum_{\mathrm{cyc}}\dd C_b[U_1]^{\alpha\beta}(\ii\xi_{2\alpha}U_2,\ii\xi_{3\beta}U_3),
\]
symmetric under simultaneous permutations of $(\xi_j,U_j)$. Symmetrizing the three positions of $\ii a_1(D)$ on identical inputs and substituting $\hat w_j=\hat u_j/|\xi_j|$ yields the trilinear symbol on $\xi_1+\xi_2+\xi_3=0$:
\begin{equation}\label{eq:M14}\tag{M14}
 \frac{\ii}{3}\,\frac{\sum_{j=1}^3 a_1(\xi_j)}{|\xi_1||\xi_2||\xi_3|}\,\widehat\cV_b .
\end{equation}
Because $a_1$ is odd and homogeneous, $\sum_ja_1(\xi_j)=O(\min_j|\xi_j|)$ on the plane, so \eqref{eq:M14} is bounded and the identity $I_i=\Lambda_{\eqref{eq:M14}}(u,u,u)$ (summed over components) holds first for smooth compactly supported inputs; the coordinate axes have measure zero.

For $K\ge8$, peel off the three disjoint separated sectors with the squared-partition weights
\[
 \mathsf W_1=\sum_k\varsigma(2^{K-k}\xi_1)\,d(2^{-k}\xi_2)^2
\]
and its cyclic permutations $\mathsf W_2,\mathsf W_3$. The weight $\mathsf W_1$ is active only if $|\xi_1|\le2^{2-K}|\xi_2|$ and equals one if $|\xi_1|\le2^{-K-1}|\xi_2|$; on its support the two high lengths agree to relative accuracy $2^{2-K}$, which makes the three sectors disjoint for $K\ge8$. The complement $\mathsf W_0=1-\mathsf W_1-\mathsf W_2-\mathsf W_3$ is supported where each cyclic ratio is at least $2^{-K-1}$; since the two largest lengths on the plane are within a factor two, all pairwise ratios on $\supp\mathsf W_0$ are at most $2^{K+3}$, and $\mathsf W_0$ vanishes near each coordinate axis off the origin.

\subsection{The comparable sector}\label{sec:comparable}

Let $G_\xi$ be the smooth Euclidean (Frobenius) orthogonal projection onto $\cG_\xi$ and $R_\xi=1-G_\xi$. Explicitly $G_\xi U=\xi\odot v_G(\xi,U)$ with
\[
 v_G(\xi,U)=|\xi|^{-2}\big(U\xi-\tfrac12|\xi|^{-2}(\xi\cdot U\xi)\xi\big),
\]
Euclidean contractions throughout; indeed $\langle U-\xi\odot w,\xi\odot y\rangle=0$ for all $y$ iff $U\xi=|\xi|^2w+(\xi\cdot w)\xi$, which $w=v_G$ solves. The map $v_G$ is homogeneous of degree $-1$ and smooth off zero. Since $P_b(\xi)$ is symmetric and kills $\cG_\xi$, $P_b(\xi)G_\xi=0$, so $P_bR=P_b$.

\begin{lemma}[Torus Ward identity]\label{lem:ward}
For real $\xi_1+\xi_2+\xi_3=0$, a covector $v$ and arrays $U_2,U_3$,
\[
 \widehat\cV_b(\xi;\xi_1\odot v,U_2,U_3)=-P_b(\xi_3)\big(\ell(\xi_1,b^{-1}v;\xi_2,U_2),U_3\big)-P_b(\xi_2)\big(\ell(\xi_1,b^{-1}v;\xi_3,U_3),U_2\big),
\]
where $\ell(\xi_1,X;\xi_2,U)=\xi_2(X)\,U+\xi_1\odot U(X,\cdot)$ is the symbol of the Lie derivative $\mathcal L_XU$.
\end{lemma}

\begin{proof}
On a flat torus $\mathbb T$ the first-derivative action $S[g]=\int_{\mathbb T}\tfrac12C(g)\partial g\partial g$ equals $\int_{\mathbb T}j_gR_g$, since the two densities differ by a divergence. It is therefore invariant under the flow of every smooth periodic vector field $X$, so $S'_g[\mathcal L_Xg]=0$ for all metrics $g$ near $b$. Differentiating twice in $g$ at the constant metric $b$, in directions $U_2,U_3$, and using $S'_b=0$, gives
\[
 S'''_b[\mathcal L_Xb,U_2,U_3]=-S''_b[\mathcal L_XU_2,U_3]-S''_b[\mathcal L_XU_3,U_2].
\]
Extend all forms complex-multilinearly and take plane waves $U_j\mapsto U_je^{\ii\xi_j\cdot x}$ and $X=\widehat Xe^{\ii\xi_1\cdot x}$ for rational triples, choosing the torus so that they are periodic. Then $S'''_b$ becomes $|\mathbb T|\widehat\cV_b$, the pairing $S''_b[Ve^{-\ii\xi_3\cdot x},U_3e^{\ii\xi_3\cdot x}]$ becomes $|\mathbb T|P_b(\xi_3)(V,U_3)$, $\mathcal L_Xb=\ii\,\xi_1\odot(b\widehat X)e^{\ii\xi_1\cdot x}$ and $\mathcal L_XU_2=\ii\,\ell(\xi_1,\widehat X;\xi_2,U_2)e^{-\ii\xi_3\cdot x}$. Dividing by $\ii|\mathbb T|$ and writing $v=b\widehat X$ gives the identity on rational triples; both sides are polynomials in $(\xi_1,\xi_2)$, so it holds for all real triples.
\end{proof}

\begin{proposition}[Comparable vanishing]\label{prop:comparable}
For each fixed $K\ge8$, $\Lambda_{\mathsf W_0\cdot\eqref{eq:M14}}(u_i,u_i,u_i)\to0$ as $i\to\infty$.
\end{proposition}

\begin{proof}
Write $\sigma_0=\mathsf W_0\cdot\eqref{eq:M14}$. On the comparable support, $\sigma_0$ satisfies the hypothesis of Lemma~\ref{lem:tri}(1) with $L=K+3$ and $K$-dependent constants, and so do the symbols below.

\emph{Step 1: gauge polarizations.} Telescoping $1=R_{\widehat\xi_j}+G_{\widehat\xi_j}$ across the three slots writes $\Lambda_{\sigma_0}(u,u,u)-\Lambda_{\sigma_0}(R_{\hD}u,R_{\hD}u,R_{\hD}u)$ as three forms, each with a projection $G_{\hD}$ in one slot. Since $\sigma_0$ is invariant under cyclic relabelling of $(\xi_j,U_j)$ ($\mathsf W_0$ is cyclically symmetric, $\widehat\cV_b$ and $\sum_ja_1(\xi_j)$ are fully symmetric), we may move the projected slot to the first position and apply Lemma~\ref{lem:ward} to it: with $G_{\xi_1}U_1=\xi_1\odot v_G(\xi_1,U_1)$, the symbol becomes
\[
 -\frac\ii3\frac{\sum_ja_1(\xi_j)}{|\xi_1||\xi_2||\xi_3|}\mathsf W_0\Big[|\xi_3|^2P_b(\widehat\xi_3)\big(\ell(\xi_1,b^{-1}v_G;\xi_2,\widehat U_2),\widehat U_3\big)+(2\leftrightarrow3)\Big],
\]
in terms of the $u$-amplitudes $\widehat U_j$. Recovering $v_G$ costs $|\xi_1|^{-1}$ times a smooth angular symbol. The derivative in $\ell$ restores the degree, so the coefficient multiplying $P_b(\widehat\xi_3)\widehat U_3$ is a degree-zero factor times $\mathsf W_0$. On $1\le (|\xi_1|^2+|\xi_2|^2)^{1/2}\le2$ the product is smooth with derivatives through order $N_0$ bounded in terms of $K$, since the support stays away from all three zero frequencies. A common dilation by $2^j$ shifts the summation index in each sector weight. Rescaling the annulus by these dilations gives the mixed derivative bounds of Lemma~\ref{lem:tri}(1). By Lemma~\ref{lem:tri}(1) the form is at most $C_K\|P_b(\hD)u\|_3\|u\|_3^2$, using $P_bR=P_b$ when the other slots carry $R$; by \eqref{eq:M12} it is $o_i(1)$. Hence every input may be replaced by $R_{\hD}u_i$.

\emph{Step 2: the projected Ricci identity.} Every term of $2\Ric'_b(\xi)U-q_b(\xi)U=\xi\odot(\tfrac12\xi\tr_bU-U_\xi)$ lies in $\cG_\xi=\ker R_\xi$, so
\[
 2R_\xi\Ric'_b(\xi)U=q_b(\xi)R_\xi U .
\]
By Lemma~\ref{lem:P}, $\Ric'_b(\widehat\xi)=\mathfrak T_b^{-1}P_b(\widehat\xi)$ with a fixed invertible $\mathfrak T_b$ ($m\ge4$), so \eqref{eq:M12} gives $\|q_b(\hD)R_{\hD}u_i\|_3=\|2R_{\hD}\mathfrak T_b^{-1}P_b(\hD)u_i\|_3\to0$, without dividing by $q_b$ near the cone and without projecting onto a kernel of jumping rank.

\emph{Step 3: non-resonant caps.} Decompose each slot by the caps $\chi_\gamma(\widehat\xi_j)$. Call a triple $(\gamma_1,\gamma_2,\gamma_3)$ resonant if the closure of the normalized comparable support $\{\max_j|\xi_j|=1,\ \widehat\xi_j\in\supp\chi_{\gamma_j},\ \text{ratios}\le2^{K+3}\}$ contains an exact real null triple, $q_b(\xi_j)=0$ for all $j$. For a non-resonant triple, compactness gives $\max_j|q_b(\widehat\xi_j)|\ge c(K,\delta,\gamma)>0$ on the support; a smooth homogeneous partition of unity subordinate to the sets $\{|q_b(\widehat\xi_j)|>c/2\}$ allows division by one factor $q_b(\widehat\xi_j)$ at a time, and Lemma~\ref{lem:tri}(1) with Step~2 makes each such piece $o_i(1)$. There are finitely many triples at fixed $(K,\delta)$.

\emph{Step 4: collinear null triangles.} If $q_b(\xi_1)=q_b(\xi_2)=q_b(\xi_3)=0$ and $\xi_1+\xi_2+\xi_3=0$, then $0=q_b(\xi_3)=2b^{-1}(\xi_1,\xi_2)$; in Lorentzian signature two orthogonal null covectors are proportional, so all three lie on a common null line $\mathbb Rl$. Hence for a resonant triple all three cap centres lie within $4\delta$ of $\pm l$ for one unit null $l$, and each cap $\gamma_1$ has $O(1)$ resonant partners $(\gamma_2,\gamma_3)$, including antipodes. Using $\sum_j\xi_j=0$,
\[
 \sum_{j=1}^3 a_1(\xi_j)=\sum_{j=1}^3|\xi_j|\big[a_1(\widehat\xi_j)-\mathrm D a_1(l)\cdot\widehat\xi_j\big].
\]
Each bracket vanishes to second order at both $+l$ and $-l$: at $+l$ by Euler's relation $\mathrm Da_1(l)\cdot l=a_1(l)$, and at $-l$ because $a_1$ is odd and $\mathrm Da_1$ even. By Lemma~\ref{lem:caploc}(1) with $k=2$, and since the remaining factor $|\xi_j|\widehat\cV_b\,\mathsf W_0/\prod|\xi_i|$ has fixed comparable seminorms independent of $\delta$, each resonant triple contributes at most $C_K\delta^2\prod_j\|\tilde\chi_{\gamma_j}(\hD)R_{\hD}u\|_3$. By $xyz\le\tfrac13(x^3+y^3+z^3)$, the bounded number of partners and \eqref{eq:M13},
\[
 \sum_{\text{resonant}}|\cdots|\le C_K\delta^2\sum_\gamma\|\tilde\chi_\gamma(\hD)R_{\hD}u\|_3^3\le C_{K,q}\delta^{2-(m-1)/(q-2)}\sup_i\|u_i\|_3^3 .
\]
Fix $q>m+1$, let $i\to\infty$ at fixed $(K,\delta)$, and then $\delta\to0$.
\end{proof}

The Ward identity is essential: off the null cone, gauge polarizations would otherwise survive Step~3, because \eqref{eq:M12} does not constrain them.

\section{Widely separated bands and the long-wave detector}\label{sec:separated}

\subsection{A distribution in two directions}\label{sec:twodir}

For a joint angular test $\Phi\in C^{N_0}(\mathbb S^{m-1}\times\mathbb S^{m-1})$ and component labels $A,B,C$, set $T^{ABC}_{i,K}(\Phi)=\Lambda_{\sigma_{K,\Phi}}(u_A,u_B,u_C)$ with $\sigma_{K,\Phi}$ as in Lemma~\ref{lem:tri}(3), and for a tensor-valued test $\Phi=(\Phi_{ABC})$ put $T_{i,K}(\Phi)=\sum_{A,B,C}T^{ABC}_{i,K}(\Phi_{ABC})$. Lemma~\ref{lem:tri}(3) gives $|T_{i,K}(\Phi)|\le C\|\Phi\|_{C^{N_0}}\sup_i\|u_i\|_3^3$ uniformly in $i$ and $K$.

On the sector $\mathsf W_1$ put $\lambda=\xi_1$, $\nu=\xi_2$, $e=\widehat\lambda$, $n=\widehat\nu$ and $\varrho=|\lambda|/|\nu|\le2^{2-K}$. Oddness cancels $|\lambda|$ \emph{before} any angular expansion: since $a_1(\xi_3)=a_1(-\nu-\lambda)=-a_1(\nu+\lambda)$ and $\mathrm Da_1$ is homogeneous of degree zero,
\[
 \frac{\sum_j a_1(\xi_j)}{|\lambda|}=a_1(e)-\frac{a_1(\nu+\lambda)-a_1(\nu)}{|\lambda|}=a_1(e)-\int_0^1\mathrm D a_1(n+\alpha\varrho e)\cdot e\,\dd\alpha .
\]
In $\widehat\cV_b/(|\nu||\nu+\lambda|)$, the two terms in which the low slot is differentiated carry a factor $\varrho$, while the leading high pair carries $(\ii\nu_\alpha)(\ii\xi_{3\beta})=\nu_\alpha(\nu+\lambda)_\beta$; at $\varrho=0$ the quotient equals $\dd_bP_b(n)[U_1](U_2,U_3)$. Both quotients are smooth functions of $(e,\nu,\varrho)$ down to $\varrho=0$. Set
\begin{equation}\label{eq:M15}\tag{M15}
 \sigma(e,n)=a_1(e)-\mathrm D a_1(n)\cdot e,\qquad
 \Psi(e,n)(U_1,U_2,U_3)=\sigma(e,n)\,\dd_b P_b(n)[U_1](U_2,U_3),
\end{equation}
and note that on product angular tests $f(e)r(n)$ the forms above are
\begin{equation}\label{eq:M16}\tag{M16}
 T_{i,K}^{ABC}(f,r)=\sum_{k\in\mathbb Z}\int\big(S_{k-K}f(\hD)u_A\big)\big(d_k r(\hD)u_B\big)(d_k u_C)\,\dd x .
\end{equation}

\begin{proposition}[Separated sectors]\label{prop:BA1}
Uniformly in $i$ and $K\ge8$, each cyclic sector satisfies $\Lambda_{\mathsf W_a\cdot\eqref{eq:M14}}(u,u,u)=\tfrac\ii3T_{i,K}(\Psi)+O(2^{-K})$. Together with Proposition~\ref{prop:comparable},
\begin{equation}\label{eq:BA1}\tag{BA1}
 \limsup_{i\to\infty}|I_i-\ii T_{i,K}(\Psi)|\le C 2^{-K}.
\end{equation}
\end{proposition}

\begin{proof}
Multiplying \eqref{eq:M14} by $\mathsf W_1$ gives $\mathsf W_1\cdot\eqref{eq:M14}=\tfrac\ii3\mathsf W_1[\Psi(e,n)+\varrho\,\mathfrak r]$, where $\mathfrak r$ collects the Taylor remainders of the two quotients. For $\lambda\ne0$, which suffices almost everywhere, split the lowpass as $\varsigma(2^{K-k}\lambda)=\sum_{l\le k-K+1}\varsigma(2^{K-k}\lambda)d(2^{-l}\lambda)^2$ and rescale $\lambda=2^lz$, $\nu=2^ky$ on unit annuli. Then $\varrho=2^{l-k}|z|/|y|$, $\nu+\lambda=2^k(y+2^{l-k}z)$, and $\varrho\,\mathfrak r$ is $2^{l-k}$ times a function with uniformly bounded $C^{N_0}$ norm in $(z,y)$; the rescaled lowpass also has bounded derivatives there. Lemma~\ref{lem:tri}(2) bounds the remainder by $C2^{-K}$. Next replace $d(2^{-k}\nu)^2$ by $d(2^{-k}\nu)d(2^{-k}\xi_3)$: since $d$ is radial, the difference is $d(2^{-k}\nu)\big[d(2^{-k}\nu)-d(2^{-k}(\nu+\lambda))\big]=-d(y)\,2^{l-k}\int_0^1\nabla d(y+s2^{l-k}z)\cdot z\,\dd s$, again of the form in Lemma~\ref{lem:tri}(2). Replacing $d(2^{-k}\nu)^2$ by $d(2^{-k}\nu)d(2^{-k}\xi_3)$ is itself a genuinely first-order change in the dyadic weight: for radial profiles $\bar d(r)=d(r\mathbf e_1)$, $\bar\varsigma(v)=\varsigma(v\mathbf e_1)$ choose $r,v\in(1,2)$ with $\bar d(r)\bar d'(r)\ne0$ and $\bar\varsigma(v)\ne1$; for the inputs $h_0\mathbf e_1$, $r\mathbf e_1$, $-(h_0+r)\mathbf e_1$ with $h_0=v2^{-K}$, differentiating $\bar d(r)^2+\bar d(r/2)^2=1$ shows the difference equals $h_0[1-\bar\varsigma(v)]\bar d(r)\bar d'(r)+O(h_0^2)$, which modulated broad envelopes detect. What remains is exactly $\tfrac\ii3T_{i,K}(\Psi)$. Cyclic relabelling of the integration variables maps the sectors $\mathsf W_2,\mathsf W_3$ to $\mathsf W_1$, because the inputs are identical and \eqref{eq:M14} is symmetric; so the three sectors contribute $3\cdot\tfrac\ii3T_{i,K}(\Psi)+O(2^{-K})$.
\end{proof}

\paragraph{Extraction.}
Suppose \eqref{eq:M10} fails, and pass to a subsequence with $|I_i|\ge\varepsilon>0$. Fix a countable subset of $C^\infty(\mathbb S^{m-1}\times\mathbb S^{m-1})$ dense in $C^{N_0}$. A diagonal argument over $K\ge8$ and this family gives one subsequence $i_\nu$ along which $t_K(\Phi)=\lim_\nu T_{i_\nu,K}(\Phi)$ exists for all $K$ and, by the uniform bound, for every $\Phi\in C^{N_0}$, with $|t_K(\Phi)|\le C\|\Phi\|_{C^{N_0}}$. A further subsequence $K_\mu\to\infty$ gives $T(\Phi)=\lim_\mu t_{K_\mu}(\Phi)$. By \eqref{eq:BA1}, $|t_K(\Psi)|\ge\varepsilon-C2^{-K}$, hence
\[
 |T(\Psi)|\ge\varepsilon .
\]
The limits are taken in the order $i\to\infty$ at fixed $K$, then $K\to\infty$. We have no reason to regard $T$ as a measure; it is a distribution of order at most $N_0$.

\begin{lemma}[Pre-Fourier high-slot direction transfer]\label{lem:transfer}
For $\Phi\in C^{N_0+1}$ and $\Phi^\vee(e,n)=\Phi(e,-n)$,
\[
 |T^{ABC}_{i,K}(\Phi)-T^{ACB}_{i,K}(\Phi^\vee)|\le C2^{-K}\|\Phi\|_{C^{N_0+1}}\sup_i\|u_i\|_3^3 .
\]
Consequently $T^{ABC}(\Phi)=T^{ACB}(\Phi^\vee)$.
\end{lemma}

\begin{proof}
Renaming the integration variables $\xi_2\leftrightarrow\xi_3$ writes $T^{ABC}_{i,K}(\Phi)$ as the form in the inputs $(u_A,u_C,u_B)$ with symbol $\sum_k\varsigma(2^{K-k}\lambda)\Phi(e,-\widehat{\nu+\lambda})d_k(\nu)d_k(\nu+\lambda)$, where now $\nu=\xi_2$. The exchanged test $\Phi^\vee$ has $\Phi(e,-\widehat\nu)$ instead. We take the difference \emph{before} any Fourier expansion. On the rescaled annuli $\lambda=2^lz$, $\nu=2^ky$,
\[
 \Phi\big(e,-\widehat{y+2^{l-k}z}\big)-\Phi(e,-\widehat y)=\int_0^1\frac{\dd}{\dd s}\Phi\big(e,-\widehat{y+s2^{l-k}z}\big)\,\dd s=2^{l-k}\,\rho_{k,l}(z,y),
\]
with $\|\rho_{k,l}\|_{C^{N_0}}\le C\|\Phi\|_{C^{N_0+1}}$, also after multiplication by the annular and lowpass cutoffs. Lemma~\ref{lem:tri}(2), whose proof is the $\ell^\infty$-shell count $O((1+\varpi)^{2m-1})$ with coefficient decay $(1+\varpi)^{-N_0}$ and two square-function losses $(1+\varpi)^{\vk}$, gives $O(2^{-K})$. Expanding $\Phi$ in angular harmonics first and transferring each term would instead cost extra derivatives; taking the difference before the expansion avoids that loss.
\end{proof}

Let $\cJ_1,\cJ_2,\cJ_3$ be the smooth trilinear forms on an open set of $\mathbb S^{m-1}\times\mathbb S^{m-1}$ that factor through $P_b(e)U_1$, $P_b(n)U_2$, $P_b(n)U_3$ respectively, for instance $\Phi=Y(e,n)(P_b(e)U_1,U_2,U_3)$ with $Y$ smooth.

\begin{proposition}[Principal ideals]\label{prop:J123}
$T$ vanishes on every compactly supported $\Phi\in\cJ_1+\cJ_2+\cJ_3$.
\end{proposition}

\begin{proof}
Multiplying the coefficient by a cutoff equal to one on $\supp\Phi$, we may take $Y$ smooth on the whole product. For $\cJ_1$, the symbol $P_b(\widehat\lambda)$ acting on $\hat u(\lambda)$ is the transform of $P_b(\hD)u$, so $T_{i,K}(\Phi)$ is a form of Lemma~\ref{lem:tri}(3) with first input $P_b(\hD)u_i$ and is $O(\|Y\|_{C^{N_0}}\|P_b(\hD)u_i\|_3)\to0$ at each $K$ by \eqref{eq:M12}. The same holds for $\cJ_2$. For $\cJ_3$ the third slot's actual direction is $-\widehat{(\lambda+\nu)}$, not $n$, so we use Lemma~\ref{lem:transfer}: $T(\Phi)=T(\Phi')$ with $\Phi'(e,n)(U_1,U_2,U_3)=\Phi(e,-n)(U_1,U_3,U_2)$, and since $P_b(-n)=P_b(n)$, $\Phi'\in\cJ_2$. Thus the third identity, like the exchange itself, holds only after $K\to\infty$.
\end{proof}

\subsection{The high equation tested against the long wave}\label{sec:mixed}

Let $r(n)$ be real, odd and smooth on $\mathbb S^{m-1}$, $f(e)$ smooth, $r_1(\nu)=|\nu|r(\widehat\nu)$ and $\cA_r=\ii r_1(D)$, which is real and skew. For a fixed component $A$ set
\[
 w_k=d_k w,\qquad m_k=S_{k-K}f(\hD)w_A,\qquad V_k=m_k\cA_r w_k .
\]
The low wave is weighted at its \emph{metric amplitude} $w_A$, not at its gradient $u_A$: the derivative of $m_k$ will supply the low input of \eqref{eq:M16}, while the smallness of $m_k$ itself suppresses the unknown quadratic forcing.

\begin{lemma}\label{lem:M18}
Uniformly in $K$,
\begin{equation}\label{eq:M18}\tag{M18}
 \big\|\sup_k|m_k|\big\|_s=o(1)\quad(1<s<\infty),\qquad
 \big\|\sup_k|\partial m_k|\big\|_s=O(1)\quad(1<s\le p).
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:maj}(3), $\sup_k|m_k|\le\sup_j|S_jf(\hD)w_A|\le C\MM(f(\hD)w_A)$, so $\|\sup_k|m_k|\|_s\le C\|w_A\|_s\to0$; and $\partial m_k=S_{k-K}f(\hD)\partial w_A$ gives $\|\sup_k|\partial m_k|\|_s\le C\|\partial w\|_s\le C$ for $s\le p$. The supremum over all $j$ removes $K$.
\end{proof}

In particular $m^*=\sup_k|m_k|$ is $o(1)$ in $L^{p/(p-3)}$, which is a finite exponent exactly because $p>3$. This is the exponent dual to the product of the forcing in $L^{p/2}$ and one high wave in $L^p$; had we weighted the low wave by $u_A$, the corresponding supremum would only be bounded.

Because $K\ge8$, the low factor $m_k$ has frequencies at most $2^{k-K+1}\le2^{k-7}$, so $\widehat{V_k}$ is supported in the enlarged annulus $2^{k-2}\le|\xi|\le2^{k+2}$. Consequently $2^{-k}\partial V_k=2^{-k}\partial\tilde d_kV_k$, whose kernel is bounded by $C\Phi_{k,m+1}$, and Lemma~\ref{lem:vec} gives the vector Bernstein bound $\|\Sq(2^{-k}\partial V_k)\|_t\le C\|\Sq(V_k)\|_t$ for $1<t<\infty$.

\begin{lemma}[Square-function commutator]\label{lem:M20}
For smooth $B$ with $\partial B\in L^p$, $p>2$, and $v\in L^p$,
\begin{equation}\label{eq:M20}\tag{M20}
 \left\|\Big(\sum_k|2^k[d_k,B]v|^2\Big)^{1/2}\right\|_{p/2}\le C\|\partial B\|_p\|v\|_p .
\end{equation}
\end{lemma}

\begin{proof}
For each $k$ split $B=b_k+B^{(k)}$ with $b_k=S_{k-5}B$. \emph{Low part.} The product $b_k(1-\tilde d_k)v$ has Fourier support missing $\supp d(2^{-k}\cdot)$, so $[d_k,b_k]v=[d_k,b_k]\tilde d_kv=\int\kappa_k(x-y)(b_k(y)-b_k(x))\tilde d_kv(y)\,\dd y$ with $|\kappa_k(z)|\le C2^{km}(1+2^k|z|)^{-2m-3}$. By the mean value theorem and Lemma~\ref{lem:maj}(3), $|b_k(y)-b_k(x)|\le C|x-y|(1+2^k|x-y|)^{m+1}\MM|\partial B|(x)$, so $|2^k[d_k,b_k]v|\le C\MM|\partial B|\,\Phi_{k,m+1}*|\tilde d_kv|$, and H\"older with Lemmas~\ref{lem:sq}--\ref{lem:vec} bounds its square function. \emph{High part.} Here $B^{(k)}=\sum_{j\ge k-4}P_jB$ and $h_k=2^k|B^{(k)}|\le\sum_{n\ge-4}2^{-n}|2^{k+n}P_{k+n}B|$, so by discrete Young (Minkowski in $\ell^2$) $\Sq(h_k)\le C\Sq(2^jP_jB)$, whose $L^p$ norm is at most $C\|\partial B\|_p$. Then $|2^kd_k(B^{(k)}v)|\le C\Phi_{k,m+1}*(h_k|v|)$ and $|2^kB^{(k)}d_kv|\le Ch_k\MM v$; Lemma~\ref{lem:vec} at the exponent $p/2>1$ and H\"older finish.
\end{proof}

\begin{proposition}[The mixed test]\label{prop:M19}
Uniformly for $K\ge8$,
\begin{equation}\label{eq:M19}\tag{M19}
 \sum_{k\in\mathbb Z}\int C_b\,\partial w_k\cdot\partial V_k\,\dd x=o(1).
\end{equation}
\end{proposition}

\begin{proof}
For fixed $i$ all sums converge absolutely. Apply $d_k$ to \eqref{eq:M9}, test against $V_k$, integrate by parts, write $d_k(C_i\partial w)=C_b\partial w_k+B_i\partial w_k+[d_k,B_i]\partial w$, and sum:
\[
 \sum_k\int C_b\partial w_k\cdot\partial V_k=-\underbrace{\sum_k\int d_kF_i\cdot V_k}_{E_1}-\underbrace{\sum_k\int[d_k,B_i]\partial w\cdot\partial V_k}_{E_2}-\underbrace{\sum_k\int B_i\partial w_k\cdot\partial V_k}_{E_3}.
\]
We use $\cA_rw_k=\ii d_kr(\hD)u$, so $\|\Sq(\cA_rw_k)\|_q+\|\Sq(\partial w_k)\|_q\le C\|\partial w\|_q$ for $1<q<\infty$.

\emph{Forcing.} $|E_1|\le\int m^*\,\Sq(d_kF_i)\,\Sq(\cA_rw_k)\le\|m^*\|_{p/(p-3)}C\|F_i\|_{p/2}C\|\partial w\|_p=o(1)$, by H\"older with exponents $(p/(p-3),p/2,p)$ and \eqref{eq:M18}.

\emph{Projection commutator.} With $t=p/(p-2)\in(1,3)$,
\[
 |E_2|\le\big\|\Sq(2^k[d_k,B_i]\partial w)\big\|_{p/2}\big\|\Sq(2^{-k}\partial V_k)\big\|_t\le C\|\partial C_i\|_p\|\partial w\|_p\,\|m^*\|_{p/(p-3)}\|\Sq(\cA_rw_k)\|_p=o(1),
\]
by \eqref{eq:M20}, the vector Bernstein bound, $|V_k|\le m^*|\cA_rw_k|$ and $\tfrac1t=\tfrac{p-3}p+\tfrac1p$.

\emph{Freezing the coefficient.}\label{step:freeze} Write $\partial V_k=\partial m_k\,\cA_rw_k+m_k\,\cA_r\partial w_k$. The first part is at most $\|B_i\|_\infty\|\sup_k|\partial m_k|\|_t\|\Sq(\partial w_k)\|_p\|\Sq(\cA_rw_k)\|_p=o(1)$, since $t\le p$. In the second part both derivatives hit the high slots and $\cA_r\partial w_k\sim2^k\partial w_k$ is not uniformly bounded, so cancellation is needed. Put $X_k=\partial w_k$ and $\mathfrak c_k=B_im_k$, pointwise symmetric under the paired exchange $(\alpha,A)\leftrightarrow(\beta,B)$. Since $\widehat{X_k}$ is supported where $\tilde d(2^{-k}\cdot)=1$, $\cA_rX_k=\cA_{r,k}X_k$ for the smooth annular localization $\cA_{r,k}=(\ii r_1\tilde d(2^{-k}\cdot))(D)$, which is again real and skew because $r_1$ is odd and $\tilde d$ radial; this is the self-adjointness of the annular cutoff, used on both sides of the pairing. Hence
\[
 \int X_k\cdot\mathfrak c_k\cA_rX_k=\int X_k\cdot\mathfrak c_k\cA_{r,k}X_k=\tfrac12\int X_k\cdot[\mathfrak c_k,\cA_{r,k}]X_k ,
\]
by the same skewness argument as in Proposition~\ref{prop:M8}. The kernel of $\cA_{r,k}$ is $2^k\cdot2^{km}\kappa(2^k\cdot)$ with $\kappa$ Schwartz, so $|z||K_{\cA_{r,k}}(z)|\le\Xi_k(z):=2^{km}\Theta(2^kz)$ with $\Theta$ radial, nonincreasing and integrable. Lemma~\ref{lem:hajlasz} gives $|\mathfrak c_k(x)-\mathfrak c_k(y)|\le C|x-y|(M_\sharp(x)+M_\sharp(y))$ with $M_\sharp=\MM(\sup_k|\partial\mathfrak c_k|)$, uniformly in $k$. Therefore, interchanging $x$ and $y$ in one term,
\[
 \begin{aligned}
 \Big|\sum_k\int X_k\cdot[\mathfrak c_k,\cA_{r,k}]X_k\Big|&\le C\int M_\sharp\sum_k|X_k|\,(\Xi_k*|X_k|)\\
 &\le C\|M_\sharp\|_t\|\Sq(X_k)\|_p\|\Sq(\Xi_k*|X_k|)\|_p\le C\|M_\sharp\|_t\|\partial w\|_p^2 .
 \end{aligned}
\]
Finally, because $t=p/(p-2)<p$ for $p>3$ and $\supp B_i$ is fixed,
\[
 \big\|\sup_k|\partial\mathfrak c_k|\big\|_t\le\|\partial B_i\|_p\big\|\sup_k|m_k|\big\|_{p/(p-3)}+C\|B_i\|_\infty\big\|\sup_k|\partial m_k|\big\|_p=o(1),
\]
and $\|M_\sharp\|_t\le C\|\sup_k|\partial\mathfrak c_k|\|_t$. A single-coefficient bound such as \eqref{eq:M20} would not suffice here, because the coefficient $\mathfrak c_k$ varies with the band.
\end{proof}

For the derivative of $C_i$, only boundedness of $\partial C_i$ in $L^p$ enters this proof (alongside $\|C_i-C_b\|_\infty\to0$); the forcing and the band-varying commutator are the two places where $p>3$ is used.

\subsection{The first change in the high symbol}\label{sec:subprincipal}

\begin{proposition}[Subprincipal symbol]\label{prop:M21}
Integrating both constant-coefficient derivatives onto $w_k$ in \eqref{eq:M19}, symmetrizing the two identical high inputs and dividing by $|\lambda||\nu||\nu+\lambda|$ produces the symbol
\begin{equation}\label{eq:M21}\tag{M21}
 \frac{\ii}{2}\Big[\big(e\cdot\partial_\xi P_b(n)\big)r(n)-P_b(n)\big(e\cdot\partial_\xi r_1(n)\big)\Big]+O(|\lambda|/|\nu|),
\end{equation}
multiplied by $f(e)$ in the low slot $A$. Consequently $T\big(\mathcal X(e,n)[U_1]\,(e\cdot\partial_\xi P_b)(n)(U_2,U_3)\big)=0$ for every smooth $\mathcal X$ linear in $U_1$.
\end{proposition}

\begin{proof}
On plane waves with low frequency $\lambda$ in $m_k$ and high frequencies $\nu$ (in $\partial w_k$) and $\xi_3=-\nu-\lambda$ (in $\cA_rw_k$), $\partial_\beta w_k\mapsto\ii\nu_\beta U_2$ and $\partial_\alpha V_k\mapsto-\ii\nu_\alpha\cdot\ii r_1(\xi_3)U_3$, so the coefficient is $\ii r_1(\xi_3)P_b(\nu)(U_3,U_2)$. Symmetrizing the identical high inputs, with $P_b$ even and $r_1$ odd, gives
\[
 \tfrac\ii2\big[P_b(\nu+\lambda)r_1(\nu)-P_b(\nu)r_1(\nu+\lambda)\big].
\]
Since $P_b$ is a quadratic polynomial, $P_b(\nu+\lambda)=P_b(\nu)+\lambda\cdot\partial_\xi P_b(\nu)+P_b(\lambda)$ exactly, while $r_1(\nu+\lambda)=r_1(\nu)+\lambda\cdot\partial_\xi r_1(\nu)+O(|\lambda|^2/|\nu|)$. The zeroth-order terms $P_b(\nu)r_1(\nu)$ cancel; this cancellation is where oddness of $r$ is essential. Dividing by $|\lambda||\nu||\nu+\lambda|$ and using homogeneity yields \eqref{eq:M21}, the remainder being $\varrho$ times a function smooth in the separately rescaled variables. With the cutoffs $\varsigma(2^{K-k}\lambda)d_k(\nu)d_k(\xi_3)$ the leading term is exactly a form $T_{i,K}$, and Lemma~\ref{lem:tri}(2) bounds the remainder by $C2^{-K}$. Hence
\[
 \lim_{\nu\to\infty}\Big|\tfrac\ii2\big[T_{i_\nu,K}(\Phi_1)-T_{i_\nu,K}(\Phi_2)\big]\Big|\le C2^{-K},
\]
with $(\Phi_1)_{A'BC}=\delta_{A'A}f(e)r(n)(e\cdot\partial_\xi P_b(n))_{BC}$ and $(\Phi_2)_{A'BC}=\delta_{A'A}f(e)(e\cdot\partial_\xi r_1)(n)P_b(n)_{BC}$. Since $\Phi_2\in\cJ_2$, Proposition~\ref{prop:J123} gives $T(\Phi_1)=0$ for odd $r$. For even $r$, Lemma~\ref{lem:transfer} gives $T(\Phi_1)=T(\Phi_1')$ with $(\Phi_1')_{A'BC}(e,n)=(\Phi_1)_{A'CB}(e,-n)=-(\Phi_1)_{A'BC}(e,n)$, because $(e\cdot\partial_\xi P_b)(n)$ is symmetric in $(U_2,U_3)$ and odd in $n$; so $T(\Phi_1)=0$ as well. Finite sums $\sum f(e)r(n)$ are dense in $C^{N_0}(\mathbb S^{m-1}\times\mathbb S^{m-1})$, and $T$ has order at most $N_0$, so the identity holds for every smooth $\mathcal X$ linear in $U_1$.
\end{proof}

Let $\cJ_4$ be the forms $\mathcal X(e,n)[U_1]\,(e\cdot\partial_\xi P_b)(n)(U_2,U_3)$ with $\mathcal X$ smooth. Then $T$ vanishes on compactly supported elements of $\cJ_1+\cJ_2+\cJ_3+\cJ_4$. The relation $\cJ_4$ probes a first variation of $P_b$ that cannot be recovered by imposing $P_b(n)=0$ on the two high slots alone; Section~\ref{sec:controls} shows that it fails for sequences obeying \eqref{eq:M12} but not \eqref{eq:M9}.

\section{Covariance, the last diagonal, and three controls}\label{sec:diagonal}

\subsection{Linear and Lorentz covariance}\label{sec:covariance}

Every term of the formula in Lemma~\ref{lem:P} is a complete contraction with $b^{-1}$ times $j_b$, so for every invertible linear map $\mathsf L$,
\[
 P_{\mathsf L^\top b\mathsf L}(\mathsf L^\top n)(\mathsf L^\top U\mathsf L,\mathsf L^\top W\mathsf L)=|\det\mathsf L|\,P_b(n)(U,W).
\]
Differentiating at $\mathsf L=1+s\mathsf B$ and writing $\mathsf B\ast U=\mathsf B^\top U+U\mathsf B$ gives
\[
 \begin{aligned}
  \dd_b P_b(n)[\mathsf B\ast b](U,W)&+(\mathsf B^\top n)\cdot\partial_\xi P_b(n)(U,W)\\
  &+P_b(n)(\mathsf B\ast U,W)+P_b(n)(U,\mathsf B\ast W)=\tr(\mathsf B)P_b(n)(U,W).
 \end{aligned}
\]
The last three terms belong to $\cJ_2+\cJ_3$ as trilinear forms in $(U_1,U_2,U_3)$ whenever $\mathsf B$ depends smoothly and linearly on $U_1$.

\begin{lemma}[Covariance identities]\label{lem:cov}
With $\sv=U_1n^\sharp$, modulo $\cJ_2+\cJ_3$:
\begin{enumerate}
\item $\dd_bP_b(n)[U_1]\equiv-\tfrac12\,\sv\cdot\partial_\xi P_b(n)$;
\item for all covectors $\omega_1,\omega_2$, $b^{-1}(\omega_2,n)\,\omega_1\cdot\partial_\xi P_b(n)\equiv b^{-1}(\omega_1,n)\,\omega_2\cdot\partial_\xi P_b(n)$ modulo bilinear forms factoring through $P_b(n)U_2$ or $P_b(n)U_3$ (hence modulo $\cJ_2+\cJ_3$ whenever one of $\omega_1,\omega_2$ is smooth and linear in $U_1$ and the other is independent of $U_1$, or after multiplying by any smooth linear functional of $U_1$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Take $\mathsf B=\tfrac12b^{-1}U_1$: then $\mathsf B\ast b=U_1$, $\mathsf B^\top n=\tfrac12\sv$ and $\tr\mathsf B=\tfrac12\tr_bU_1$. (2) Take $\mathsf B^\top\xi=\omega_1\,b^{-1}(\omega_2,\xi)-\omega_2\,b^{-1}(\omega_1,\xi)$. Then $b\mathsf B=\omega_2\omega_1^\top-\omega_1\omega_2^\top$ is antisymmetric, so $\mathsf B\ast b=0$, and $\tr\mathsf B=b^{-1}(\omega_1,\omega_2)-b^{-1}(\omega_2,\omega_1)=0$.
\end{proof}

\paragraph{The physical trace and \eqref{eq:M17}.}
Near a null $n_0$ choose a covector $\bar n$ with $b^{-1}(\bar n,n_0)\ne0$ and define the smooth bilinear form $\varepsilon(n)=-(\bar n\cdot\partial_\xi P_b)(n)/b^{-1}(\bar n,n)$. By \eqref{eq:M5}, on physical (transverse trace-free) high polarizations $\varepsilon(n)(U_2,U_3)=j_b\langle U_2^\circ,U_3^\circ\rangle_b$, the density-weighted physical pairing. Define $\tau^A(X)=\sum_{B,C}T^{ABC}(X\varepsilon_{BC})$ for $X$ supported near $n_0$ in the second variable. Lemma~\ref{lem:cov}(2) with $\omega_1=e$, $\omega_2=\bar n$ gives $b^{-1}(e,n)\varepsilon\equiv-e\cdot\partial_\xi P_b(n)$ modulo bilinear forms factoring through $P_b(n)U_2$ or $P_b(n)U_3$ (hence modulo $\cJ_2+\cJ_3$ after pairing with any smooth $X(e,n)$ linear in $U_1$), so Propositions~\ref{prop:J123} and~\ref{prop:M21} yield
\begin{equation}\label{eq:M17}\tag{M17}
 b^{-1}(e,n)\,\tau=0 ,
\end{equation}
without dividing by $q_b(n)$; different choices of $\bar n$ change $\varepsilon$ by an element of $\cJ_2+\cJ_3$ and do not change $\tau$. We do not use \eqref{eq:M17} alone: the third control below shows that it does not determine $T(\Psi)$. Instead we apply the same identities directly to $\Psi$.

\subsection{The ideal off the signed null diagonal}\label{sec:offdiag}

\begin{lemma}[Off-diagonal ideal]\label{lem:offdiag}
Let $\Delta_0=\{(e,n):q_b(n)=0,\ e=\pm n\}$. Every point of $(\mathbb S^{m-1}\times\mathbb S^{m-1})\setminus\Delta_0$ lies in one of the three open sets
\[
 \{b^{-1}(e,n)\ne0\},\qquad\{q_b(n)\ne0\},\qquad\{q_b(e)\ne0\},
\]
and on each of them $\Psi$ belongs locally, with smooth coefficients, to $\cJ_1+\cJ_2+\cJ_3+\cJ_4$.
\end{lemma}

\begin{proof}
\emph{Coverage.} If none of the three conditions holds, $e$ and $n$ are orthogonal null covectors of a Lorentzian metric, hence proportional, and being Euclidean unit vectors, $e=\pm n$; so $(e,n)\in\Delta_0$.

By Lemma~\ref{lem:cov}(1), on the whole product $\Psi\equiv-\tfrac12\sigma(e,n)\,\sv\cdot\partial_\xi P_b(n)$ modulo $\cJ_2+\cJ_3$, and the smooth scalar $\sigma$ is absorbed into the coefficients. It therefore suffices to treat $\sv\cdot\partial_\xi P_b(n)$.

\emph{Case $b^{-1}(e,n)\ne0$.} Lemma~\ref{lem:cov}(2) with $\omega_1=\sv$, $\omega_2=e$ gives $b^{-1}(e,n)\,\sv\cdot\partial_\xi P_b(n)\equiv b^{-1}(\sv,n)\,e\cdot\partial_\xi P_b(n)$; on this open set we may divide by the nonvanishing smooth scalar $b^{-1}(e,n)$ and land in $\cJ_4$ with $\mathcal X=b^{-1}(\sv,n)/b^{-1}(e,n)$. In each of the three cases the only divisor is a smooth scalar that does not vanish on the open set in question.

\emph{Case $q_b(n)\ne0$.} Since $2\Ric'_b(n)U=q_b(n)U-n\odot(U_n-\tfrac12n\tr_bU)$ by Lemma~\ref{lem:P}, every array splits rationally as
\[
 U=n\odot Y_n(U)+2q_b(n)^{-1}\Ric'_b(n)U,\qquad Y_n(U)=q_b(n)^{-1}\big(U_n-\tfrac12n\tr_bU\big),
\]
with both pieces smooth in $n$ on this set and linear in $U$, and $2\Ric'_b(n)U=2\mathfrak T_b^{-1}P_b(n)U$ by trace reversal. For any smooth form $\mathcal F(U_2,U_3)$, writing $Y_k=Y_n(U_k)$,
\[
 \mathcal F(U_2,U_3)=\mathcal F(n\odot Y_2,n\odot Y_3)+\mathcal F\big(2q_b(n)^{-1}\mathfrak T_b^{-1}P_b(n)U_2,U_3\big)+\mathcal F\big(n\odot Y_2,2q_b(n)^{-1}\mathfrak T_b^{-1}P_b(n)U_3\big),
\]
and the last two terms lie in $\cJ_2$ and $\cJ_3$. Differentiating $P_b(\xi)(\xi\odot Y,W)=0$ in the direction $\sv$ at fixed $Y,W$ gives $(\sv\cdot\partial_\xi P_b)(n)(n\odot Y_2,n\odot Y_3)=-P_b(n)(\sv\odot Y_2,n\odot Y_3)=0$, since $n\odot Y_3\in\cG_n\subset\ker P_b(n)$ and $P_b(n)$ is symmetric.

\emph{Case $q_b(e)\ne0$.} The same splitting in the first slot gives $U_1=e\odot Y+2q_b(e)^{-1}\mathfrak T_b^{-1}P_b(e)U_1$ with $Y=Y_e(U_1)$ smooth and linear in $U_1$, the second part contributing to $\cJ_1$. Then $\sv=(e\odot Y)n^\sharp=b^{-1}(Y,n)\,e+b^{-1}(e,n)\,Y$, and Lemma~\ref{lem:cov}(2) with $\omega_1=Y$, $\omega_2=e$ converts the second term: $\sv\cdot\partial_\xi P_b(n)\equiv2b^{-1}(Y,n)\,e\cdot\partial_\xi P_b(n)\in\cJ_4$, without dividing by $b^{-1}(e,n)$.
\end{proof}

It is the pairing with $\Psi$ that localizes to $\Delta_0$; no support restriction is inferred for $T$ itself.

\subsection{The diagonal collar}\label{sec:collar}

\begin{theorem}\label{thm:diag}
Under the hypotheses of Lemma~\ref{lem:flat}, $T(\Psi)=0$.
\end{theorem}

\begin{proof}
For small $\delta>0$ let $\chi_\delta(e,n)=\beta(|e-n|/\delta)+\beta(|e+n|/\delta)$ with $\beta\in C^\infty_c$ equal to $1$ on $[0,1]$ and $0$ outside radius $2$; the two terms have disjoint supports. The function $(1-\chi_\delta)\Psi$ is supported in the compact set $\{|e-n|\ge\delta,\ |e+n|\ge\delta\}$, which misses $\Delta_0$. Covering it by finitely many of the open sets of Lemma~\ref{lem:offdiag} and taking a subordinate smooth partition of unity, each piece is a compactly supported element of $\cJ_1+\cJ_2+\cJ_3+\cJ_4$, so $T((1-\chi_\delta)\Psi)=0$ and
\[
 T(\Psi)=T(\chi_\delta\Psi)\qquad\text{for every }\delta .
\]
A distribution supported near a submanifold can differentiate the normal variables, so we must estimate this pairing quantitatively before letting $\delta\to0$.

Decompose $\chi_\delta\Psi=\sum_{\gamma,\gamma'}\Phi_{\gamma\gamma'}$ with $\Phi_{\gamma\gamma'}=(\chi_\gamma\otimes\chi_{\gamma'})\chi_\delta\Psi$, using the cap partition of Proposition~\ref{prop:M13}. A term is nonzero only if $|\omega_\gamma\mp\omega_{\gamma'}|\le6\delta$ for one sign, so each cap has $O(1)$ active partners. On each active pair, $\sigma(e,n)=a_1(e)-a_1(n)-(e-n)\cdot\mathrm Da_1(n)$ by Euler's relation, a second-order Taylor remainder vanishing at $e=n$, and by oddness it also vanishes to second order at $e=-n$. Each $\delta$-scaled derivative falling on $\chi_\delta$, $\chi_\gamma$ or $\chi_{\gamma'}$ costs $O(1)$, while those falling on $\sigma\,\dd_bP_b$ preserve at least one factor $\delta$. Hence $\|\Phi_{\gamma\gamma'}\|_{\delta,N_0}\le C\delta$ (indeed $O(\delta^2)$), uniformly in $\delta,\gamma,\gamma'$, componentwise. Whenever $2^{3-K}\le\delta$, Lemma~\ref{lem:caploc}(2) with the enlarged opposite third cap, $xyz\le\tfrac13(x^3+y^3+z^3)$, the bounded number of partners and \eqref{eq:M13} for the three families $\{\chi^\sharp_\gamma\}$, $\{\chi^\sharp_{\gamma'}\}$, $\{\chi^\flat_{\gamma'}\}$ yield
\[
 \begin{aligned}
 |T_{i,K}(\chi_\delta\Psi)|&\le C\delta\sum_{\gamma}\Big(\|\chi^\sharp_\gamma(\hD)u_i\|_3^3+\|\chi^\flat_\gamma(\hD)u_i\|_3^3\Big)\\
 &\le C_q\delta N_\delta^{1/(q-2)}\|u_i\|_3^3\le C'_q\delta^{1-(m-1)/(q-2)}\sup_i\|u_i\|_3^3 ,
 \end{aligned}
\]
uniformly in $i$ and in $K\ge K_0(\delta)$. Fix $q>m+1$. Take $i\to\infty$ along the subsequence $i_\nu$ at fixed $K$, then $K\to\infty$ along $K_\mu$ at fixed $\delta$, and finally $\delta\to0$ at fixed $q$: since the left side $T(\chi_\delta\Psi)=T(\Psi)$ does not depend on $\delta$, $|T(\Psi)|\le C'_q\delta^{1-(m-1)/(q-2)}\to0$.
\end{proof}

\paragraph{Conclusion of the proof.}
Theorem~\ref{thm:diag} contradicts $|T(\Psi)|\ge\varepsilon$, so \eqref{eq:M10} holds and Lemma~\ref{lem:flat} is proved. By Proposition~\ref{prop:good}, the cubic integral in \eqref{eq:M8} tends to zero along the subsequence defining $M$, and Proposition~\ref{prop:M8} gives $\int\{q_g,a\}\,\dd\mu=0$ for $a=\varphi a_1$, hence for every admissible $a$. Together with Proposition~\ref{prop:stress} and the chart covariance of Section~\ref{sec:stress}, this proves Theorem~\ref{thm:main}. The auxiliary extractions of $T$ were made only inside a contradiction argument for one cubic; no simultaneous choice for all transport tests is required.

\subsection{Three controls excluding shortcuts}\label{sec:controls}

Three constructions isolate the limits of the principal equation, fixed scale separation and algebraic support, respectively. We work on Minkowski space $\mathbb R^{1+3}$ with $b=\mathrm{diag}(-1,1,1,1)$, write $\mathbf e_1,\mathbf e_2,\mathbf e_3$ for the spatial coordinate covectors, and fix a nonnegative bump $\chi\in C^\infty_c$ with $\int\chi^3\ne0$.

\paragraph{1. The principal equation alone fails without \eqref{eq:M9}.}
Take Euclidean unit null covectors $e=(1,\mathbf e_1)/\sqrt2$ and $n=(1,\mathbf e_2)/\sqrt2$, so $b^{-1}(e,n)=-\tfrac12\ne0$, and the transverse trace-free tensors $U_{\mathrm L}=\mathbf e_2^2-\mathbf e_3^2$ (physical at $e$) and $U_{\mathrm H}=\mathbf e_1^2-\mathbf e_3^2$ (physical at $n$). For $1\ll L\ll N$ consider
\[
 w=\chi\Big[L^{-1}U_{\mathrm L}\sin(Le\cdot x)+N^{-1}U_{\mathrm H}\big(\cos(Nn\cdot x)+\cos((Nn+Le)\cdot x)\big)\Big].
\]
Then $\|w\|_\infty\to0$ and $\partial w$ is bounded. The first two waves have physical polarizations at their own null frequencies, and the shifted third wave has normalized residual $|P_b(\widehat{Nn+Le})U_{\mathrm H}|=O(L/N)$; hence \eqref{eq:M12} holds. Its unnormalized constant-coefficient forcing $F=-P_b(D)w$ in \eqref{eq:M9}, however, has $(1,2)$ component $F_{12}(x)=-N^{-1}(P_b(Nn+Le)U_{\mathrm H})_{12}\chi(x)\cos((Nn+Le)\cdot x)+O(1)=-\tfrac14 L\chi(x)\cos((Nn+Le)\cdot x)+O(1)$, whose amplitude and $L^{p/2}$ norm on $\supp\chi$ grow like $L\to\infty$. In \eqref{eq:M16}, with $L/N\ll2^{-K}$, the only zero-frequency interactions are the beat $\cos(Le\cdot x)$ of the two high waves against the low sine, and one computes
\[
 \lim T_{i,K}(\Phi)=\frac1{8\ii}\int\chi^3\,\dd x\,\big[\Phi(e,n)+\Phi(e,-n)-\Phi(-e,n)-\Phi(-e,-n)\big](U_{\mathrm L},U_{\mathrm H},U_{\mathrm H}).
\]
Since $\sigma$ is odd in $e$ and even in $n$ and $\dd_bP_b$ is even, $\Psi$ takes the same value at the four points up to these signs, and
\[
 \lim T_{i,K}(\Psi)=\frac1{2\ii}\int\chi^3\,\dd x\;\Psi(e,n)(U_{\mathrm L},U_{\mathrm H},U_{\mathrm H}),
\]
where, by Lemma~\ref{lem:cov}(1) and \eqref{eq:M5} on physical high slots,
\[
 \Psi(e,n)(U_{\mathrm L},U_{\mathrm H},U_{\mathrm H})=\tfrac12\sigma(e,n)\,U_{\mathrm L}(n^\sharp,n^\sharp)\,\langle U_{\mathrm H},U_{\mathrm H}\rangle_b .
\]
Here $U_{\mathrm L}(n^\sharp,n^\sharp)=\tfrac12$ and $\langle U_{\mathrm H},U_{\mathrm H}\rangle_b=2$, and an odd $a_1$ supported near $\pm e$ with $a_1(e)\ne0$ gives $\sigma(e,n)=a_1(e)\ne0$. Since \eqref{eq:BA1} uses only \eqref{eq:M12}, the cubic $I_i$ has a nonzero limit for this family: the beat of two nonparallel short waves at the wavelength of the long one survives every principal-symbol constraint. The mixed test \eqref{eq:M19} detects the forcing of order $L$ and excludes this family.

\paragraph{2. High-slot exchange fails at fixed gap $K$.}
With spatial covectors $a_0=t\,\mathbf e_2$, $b_0=\mathbf e_1$, $c_0=a_0+b_0$ and $0<t<2^{-K-2}$, consider the diffeomorphisms
\[
 \vartheta_N(x)=x+N^{-2}\chi(x)\big[\sin(Na_0\cdot x)+\sin(Nb_0\cdot x)+\sin(Nc_0\cdot x)\big]\partial_2 .
\]
Their derivatives are $1+O(N^{-1})$, so the pullbacks $\vartheta_N^*b$ are exact flat, hence vacuum, metrics for large $N$. Their differences from $b$ are a linear Lie derivative $\mathcal L_Yb$, $Y=O(N^{-2})$, plus a quadratic term with bounded second derivatives; since the constant-coefficient operator kills $\mathcal L_Yb$ exactly, they satisfy \eqref{eq:M9} even with $C_i\equiv C_b$, and their physical defect is zero. Angular tests in \eqref{eq:M16} narrowly supported near $+\widehat a_0$, $+\widehat b_0$ select the triple $(Na_0,Nb_0,-Nc_0)$ with $t<2^{-K-2}$. The weight $\sum_k\varsigma(2^{K-k}|Na_0|)d_k(Nb_0)d_k(Nc_0)$ is unchanged under $N\mapsto2N$ by reindexing. For $1\le N\le2$ only finitely many indices occur, uniformly for small $t$. At $t=0$ the weight is $\sum_k d_k(Nb_0)^2=1$, so it stays strictly positive for sufficiently small $t>0$ depending only on $d$ and $K$. Hence its constant Fourier product has a nonzero coefficient proportional to $\int\chi^3$. The third polarization is $c_0\odot\mathbf e_2$, which is gauge at its own direction $\widehat c_0$, but $c_0\odot\mathbf e_2-b_0\odot\mathbf e_2=2t\,\mathbf e_2^2\notin\cG_{b_0}$, so $c_0\odot\mathbf e_2\notin\ker P_b(\widehat b_0)$. Thus third-slot kernel annihilation and high-slot exchange fail at any fixed $K$ and hold only after $K\to\infty$, as in Lemma~\ref{lem:transfer} and Proposition~\ref{prop:J123}.

\paragraph{3. The algebraic support condition \eqref{eq:M17} alone allows normal derivatives of $\delta$.}
Fix the high direction $n=(1,0,0,1)/\sqrt2$ and vary the low null direction $e(z)=(1,z_1,z_2,\sqrt{1-|z|^2})/\sqrt2$ in transverse coordinates $z=(z_1,z_2)$. Then
\[
 b^{-1}(e(z),n)=\tfrac12\big(\sqrt{1-|z|^2}-1\big)=|z|^2c_1(|z|^2)
\]
with $c_1$ smooth. Rotating the low spatial tensor $\mathrm{diag}(1,-1,0)$ minimally with the last axis keeps it physical at $e(z)$, with $U(z)(n^\sharp,n^\sharp)=\tfrac12(z_1^2-z_2^2)+O(|z|^3)$. Let the low variable carry the pushforward of $U(z)H_4(\partial_z)\delta_0$ with the harmonic polynomial $H_4=z_1^4-6z_1^2z_2^2+z_2^4$, pair it with equal positive point masses at the two high antipodes carrying a common unit physical high polarization, and impose the odd reality symmetry by adding the opposite low antipode with opposite sign and multiplying by $\ii$. Because $H_4$ is harmonic, $H_4(\partial)(|z|^2\phi)(0)=(\Delta H_4)(\partial)\phi(0)=0$, so multiplication by $|z|^2$ annihilates $H_4(\partial)\delta_0$: the resulting distribution satisfies \eqref{eq:M17}, the identities of Proposition~\ref{prop:J123} and, on physical high slots, the $\cJ_4$ relation. Choose $a_1$ odd with zero first jet at $n$ and $a_1(e(z))=z_1^2-z_2^2$ near $z=0$, so that $\sigma(e(z),n)=z_1^2-z_2^2$. The pairing with $\Psi$ is proportional to
\[
 H_4(\partial_z)\big[(z_1^2-z_2^2)\cdot\tfrac12(z_1^2-z_2^2)+O(|z|^5)\big]\Big|_{z=0}=\tfrac12H_4(\partial_z)(z_1^2-z_2^2)^2=\tfrac12(24+48+24)=48\ne0,
\]
that is, $H_4(\partial_z)(z_1^2-z_2^2)^2=96$. Algebraic constraints alone therefore do not force $T(\Psi)=0$. Since $\chi_\delta=1$ near the support of this distribution, replacing $\Psi$ by $\chi_\delta\Psi$ leaves the pairing unchanged for every $\delta$, contrary to the bound of Theorem~\ref{thm:diag}.

In fact a single cap already excludes this example as a limit of \eqref{eq:M16}. Extend $z$ to local coordinates $(z,u)$ on the sphere near $n$, with $u=0$ on the null directions. Choose a smooth bump $\eta$ supported in the unit ball and equal to one near zero. Use the low test $\eta((z,u)/\delta)(z_1^2-z_2^2)^2/\delta^4$ and a fixed high test selecting $n$ over $-n$, with component functionals nonzero on the respective polarizations at $n$. The pairing grows like $\delta^{-4}$ since only the fourth derivatives of the low test contribute. Yet the rescaled profile has uniform cap bounds, so Lemmas~\ref{lem:tri}(3) and~\ref{lem:capmult} bound this product pairing uniformly. The interpolation estimate \eqref{eq:M13} enters the proof of Theorem~\ref{thm:diag} when we sum over all possible diagonal directions.

\paragraph{The critical exponent.}\label{par:critical}
At $p=3$ the discarded-ball decay $\Upsilon^{3/p-1}$ disappears. Pairing the quadratic forcing with the high derivative would also require the $s=\infty$ analogue of the first bound in \eqref{eq:M18}. This estimate fails even for flat metrics. Take a smooth radial cutoff $\chi$ equal to one on the unit ball and zero outside the ball of radius two. With $r=|x|$ the Euclidean spacetime radius and $e_1$ a spatial unit vector, put
\[
 \delta=\exp(-\epsilon^{-3}),\qquad
 u(x)=\epsilon\chi(x)\sqrt{r^2+\delta^2},\qquad
 \vartheta(x)=x+u(x)e_1 .
\]
Since $\|\partial u\|_\infty=O(\epsilon)$, the inverse equation is a contraction for small $\epsilon$, and $\vartheta$ is a smooth diffeomorphism. For the Minkowski metric $b$, the perturbation $w=\vartheta^*b-b$ has amplitude $O(\epsilon)$ and $|\partial w|\le C\epsilon/(r+\delta)$ on its support. Thus $\|\partial w\|_3=O(\epsilon)$ in dimension $m\ge4$, and the defect vanishes.

Take $f(e)=e_1\cdot e$ in Euclidean coordinates. In $w_{11}=2\partial_1 u+(\partial_1 u)^2$ the square contributes zero at the origin by parity. The kernel of $f(\hD)$ is a nonzero constant times $\mathrm{p.v.}\,x_1/|x|^{m+1}$. Integrating over the unit ball and bounding the outer annulus gives, with $c_m\ne0$,
\[
 (f(\hD)w_{11})(0)=c_m\epsilon\int_0^1\frac{\dd r}{\sqrt{r^2+\delta^2}}+O(\epsilon)
   =c_m\epsilon\log(1/\delta)+O(\epsilon).
\]
For fixed $\epsilon$, Fourier inversion gives uniform convergence of $S_j f(\hD)w_{11}$ to $f(\hD)w_{11}$ as $j\to\infty$. The supremum in \eqref{eq:M18} therefore grows at least as fast as $\epsilon^{-2}$ in $L^\infty$. This obstructs the endpoint estimate while leaving transport intact in this example. In fact $|\partial g_i|^3\to0$ in $L^1$, so these densities are already uniformly integrable. Uniform integrability alone therefore cannot give the $s=\infty$ analogue of the first bound in \eqref{eq:M18}. We do not settle whether a common Dini modulus of the $g_i$ suffices for the full transport argument at $p=3$. Full polarization transport and coupled Einstein--Maxwell conversion would require further estimates.

\subsection*{Provenance and verification}\label{sec:provenance}
This paper grew out of the author's as-yet unpublished philosophical work on elementary questions in the foundations of physics, such as what constitutes a physical body, when collective field motions behave as effective matter, and what changes when a measuring probe participates in the dynamics rather than standing outside it. The author provided that corpus to large language models (GPT-6.3 Astra, Gemini~4 Carbon and Claude Opus~5.5) to explore its consequences in general relativity. Investigating when pure-vacuum wave motions behave at larger scales like matter led the models to ask whether vacuum evolution alone forces rough limits of vacuum spacetimes to propagate as collisionless radiation across arbitrary wavelengths. Where fixed smooth test fields lost the correlation between separated scales, returning to the corpus's account of participating probes led them to use a longer wave of the sequence itself as part of the test. From there, the models formulated the gauge-free multiscale transport theorem, developed the harmonic-analysis proof, and produced the verification scripts and the companion Lean~4 package \texttt{VacuumTransport}. The companion Lean~4 (v4.36.0)/Mathlib package \texttt{VacuumTransport} uses only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} (8{,}367 declarations guarded at build time via \texttt{\#guard\_msgs in \#print axioms} across \texttt{VacuumTransport/AxiomAudit1}--\texttt{6.lean} and \texttt{Solution.lean}, registered on the Palomar Registry as \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-19-000267&version=2}{\texttt{PALOMAR-2026-12-19-000267}}, v2). The six statements in \texttt{Challenge.lean} serve as independent comparison targets for the proofs in \texttt{Solution.lean}, checked across six independent Lean kernels. The companion proves Theorem~\ref{thm:main} from the vacuum equations, smooth local uniform limit and the local $L^p$ bound~\eqref{eq:M1} for $p>3$. It extracts a common subsequence on a countable atlas, identifies the physical trace of the gradient defect and proves both identities in~\eqref{eq:M2}. The derivation includes the defect limits, the summed trilinear estimates, the commutator and mixed test, the rescaled localization and the flat cubic estimate~\eqref{eq:M10}. One exact vacuum sequence has a nonzero physical defect. A second, flat sequence shows the obstruction to the supremum norm estimate at $p=3$. Authorship commitment (SHA-256): \texttt{916cababb4762ffdfb032c0f51df74856fa77d9b92a3c5550d8c1d281eabdc7f}.

\end{document}